\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Prim}{\operatorname{Prim}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\ord}{\operatorname{ord}}

\begin{document}
\title[Primitive readings of a specified free factor]{Primitive readings of a specified free factor and ordinary Andrews--Curtis moves}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}
\begin{abstract}
Let $X=F(x,y)$ and $E=F(x,y,u,v)$. Given $P=(P_1,P_2)\in X^2$, let $a,b\colon E\to X$ fix $x,y$ and send $(u,v)$ to $P$ and $(1,1)$, respectively. We prove that $P$ belongs to the ordinary Andrews--Curtis orbit of $(x,y)$ exactly when its exponent determinant is $\pm1$ and $a(H\cap\ker b)$ contains a primitive element of $X$ for some proper free factor $H$ of $E$. We decide the primitive condition for a specified $H$ given by a basis. More generally, for homomorphisms from a free group of rank at most three to $X$ and any finite-rank free group, we decide primitive occurrence in the first image of the second kernel using integer-weighted circuits. For each $N\ge1$ we construct a pair of cyclically reduced words in the orbit, of total length $64N+44$, for which every working proper factor has more than $N$ Stallings vertices. The unbounded existential search remains open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $X=F(x,y)$ be the free group of rank two with ordered free basis $(x,y)$. The ordinary Andrews--Curtis problem in rank two~\cite[\S1]{AndrewsCurtis1965} asks which ordered pairs $P=(P_1,P_2)\in X^2$ can be transformed into $(x,y)$ by elementary row inversions, row multiplications, and conjugations of individual rows by elements of $X$, without introducing temporary generator--relator pairs. Every pair in the ordinary orbit $\mathcal{A}$ of $(x,y)$ normally generates $X$ and has exponent matrix of determinant $\pm 1$ in the abelianization $X^{\mathrm{ab}}\cong\Z^2$. Whether every pair normally generating $X$ lies in $\mathcal{A}$ is the rank-two case of the ordinary Andrews--Curtis conjecture and remains open.

To analyze membership in $\mathcal{A}$ without fixing a particular sequence of conjugators in advance, adjoin two formal tip letters $u,v$ to the data letters $x,y$ to form the rank-four free group $E=F(x,y,u,v)$, and compare two homomorphisms $a,b\colon E\to X$. Under $b$, the tips $u,v$ are erased while $x,y$ are fixed; under $a$, the tips $u,v$ are evaluated at $P_1,P_2$ while $x,y$ are fixed. Evaluating the full erasing kernel $\ker b=\nc{u,v}_E$ under $a$ recovers the normal closure $\nc{P_1,P_2}_X$: together with unimodularity, the presence of a primitive element of $X$ inside $a(\ker b)$ characterizes normal generation of $X$ (Lemma~\ref{lem:full-source-normal}).

The purpose of this paper is to establish what changes when the ambient source $E$ is replaced by a \emph{proper free factor} $H<E$, and to separate rigorously the decidable problem for a \emph{specified} proper free factor from the open \emph{unbounded existential problem} ranging over all proper free factors of $E$.

\subsection{Definitions and main results}\label{subsec:statements}

We use $\N=\{0,1,2,\dots\}$. Throughout the paper, free groups have finite rank unless stated otherwise. Subgroups and kernels may have infinite rank, in which case primitivity uses arbitrary free bases. For a free group $G$ of rank $r\ge 0$, a \emph{free basis} of $G$ is an ordered $r$-tuple generating $G$ freely; when $r=0$, the unique free basis of the trivial group $\{1\}$ is the empty tuple. We write $\Prim(G)$ for the set of \emph{primitive} elements of $G$, meaning elements belonging to at least one free basis of $G$. In particular, $\Prim(\{1\})=\varnothing$ and $1\notin\Prim(G)$ for every free group $G$. A subgroup $H\le G$ is a \emph{free factor} of $G$ if $G=H*K$ for some subgroup $K\le G$, and is \emph{proper} if $H\ne G$. For any subset $S\subseteq G$, $\nc{S}_G$ denotes the normal closure of $S$ in $G$.

\begin{definition}\label{def:moves-readings}
Let $G$ be a group and $k\ge 1$. An \emph{elementary ordinary Andrews--Curtis move} (briefly, an \emph{ordinary move}) on an ordered $k$-tuple $R=(R_1,\dots,R_k)\in G^k$ replaces one entry $R_i$ ($1\le i\le k$) by:
\begin{enumerate}
\item $R_i^{-1}$ (\emph{inversion});
\item $R_i R_j$ for some index $j\ne i$ (\emph{right multiplication}); or
\item $g R_i g^{-1}$ for some element $g\in G$ (\emph{conjugation}).
\end{enumerate}
On $X=F(x,y)$, we denote by $\mathcal{A}\subseteq X^2$ the set of pairs $P=(P_1,P_2)$ reachable from $(x,y)$ by finitely many ordinary moves in $X$, and by $\mathcal{B}\subseteq X^2$ the set of pairs satisfying $\nc{P_1,P_2}_X=X$. For $w\in X$, let $(\exp_x(w),\exp_y(w))\in\Z^2$ be the signed exponent sums of $x$ and $y$ in $w$. For $P=(P_1,P_2)\in X^2$, set
\[
  M(P)=\begin{pmatrix}\exp_x(P_1)&\exp_y(P_1)\\ \exp_x(P_2)&\exp_y(P_2)\end{pmatrix}\in M_2(\Z),\qquad
  \Delta(P)=\det M(P)\in\Z.
\]
Let $E=F(x,y,u,v)$, and define the evaluation and erasure epimorphisms $a,b\colon E\to X$ on the basis $(x,y,u,v)$ by
\begin{equation}\label{eq:ab-maps}
  a(x,y,u,v)=(x,y,P_1,P_2),\qquad b(x,y,u,v)=(x,y,1,1).
\end{equation}
For any subgroup $H\le E$, define its \emph{reading set} for $P$ by $D_H(P)=a(H\cap\ker b)\le X$ (written $D_H$ when $P$ is fixed). We say that $H$ \emph{works} for $P$ if $D_H(P)\cap\Prim(X)\ne\varnothing$.
\end{definition}

Note that the condition $D_H(P)\cap\Prim(X)\ne\varnothing$ demands only that some element $z\in H\cap\ker b$ map under $a$ to a primitive element of $X$; it imposes no primitivity requirement on $z$ itself and places no determinant hypothesis on $P$. Our first theorem shows that combining $|\Delta(P)|=1$ with existence of a working proper free factor characterizes $\mathcal{A}$ unconditionally, and that every primitive reading from a proper free factor automatically admits a primitive lift inside the same factor.

\begin{theorem}\label{thm:criterion}
For every ordered pair $P=(P_1,P_2)\in X^2$, the following assertions are equivalent:
\begin{enumerate}
\item $P\in\mathcal{A}$.
\item $|\Delta(P)|=1$ and some proper free factor $H<E$ works for $P$.
\item $|\Delta(P)|=1$ and there exists $p\in\Prim(E)\cap\ker b$ such that $a(p)\in\Prim(X)$.
\end{enumerate}
Moreover, in \textup{(2)} one may prescribe $\rk(H)$ to be any fixed integer $r\in\{1,2,3\}$. Whenever a proper free factor $H<E$ works for $P$, every element $w\in D_H(P)\cap\Prim(X)$ admits a preimage $p\in\Prim(H)\cap\ker b$ satisfying $a(p)=w$.
\end{theorem}

The determinant condition $|\Delta(P)|=1$ in Theorem~\ref{thm:criterion} cannot be omitted on arbitrary pairs: for $P=(x,y^2)$, the rank-one proper free factor $H=\langle u\rangle$ satisfies $u\in H\cap\ker b$ and $a(u)=x\in\Prim(X)$, yet $\Delta(P)=2$ precludes membership in $\mathcal{A}$. When $P\in\mathcal{B}$, abelianizing $\nc{P_1,P_2}_X=X$ yields $|\Delta(P)|=1$ automatically.

Our second main result solves the decision problem when the proper free factor $H$ is \emph{specified} as part of the input, and establishes a more general decision procedure for pairs of homomorphisms from a common free source of rank at most three.

\begin{theorem}\label{thm:specified-factor}
There is an algorithm which, given $P=(P_1,P_2)\in X^2$ and a finite tuple $F=(f_1,\dots,f_s)$ of words in $E=F(x,y,u,v)$, verifies whether $F$ is a free basis of a proper free factor $H<E$ and, when it is, decides whether $H$ works for $P$.

More generally, given a free group $L$ of rank at most three with a specified free basis, a free group $B$ of finite rank with a specified free basis, and homomorphisms $\alpha\colon L\to X$ and $\beta\colon L\to B$ specified on the basis of $L$, it is decidable whether $\alpha(\ker\beta)\cap\Prim(X)\ne\varnothing$.
\end{theorem}

When $\rk(L)-\rk(\beta(L))\le 1$, Theorem~\ref{thm:specified-factor} reduces via Magnus's Freiheitssatz~\cite{Magnus1930} to testing primitivity in $X$ of at most one word. When $\rk(L)-\rk(\beta(L))\ge 2$, the bound $\rk(L)\le 3$ forces $\rk(\beta(L))\le 1$, so $\beta(L)$ is cyclic or trivial; $\alpha(\ker\beta)$ then becomes the kernel of a homomorphism $\lambda\colon U\to\Z/m\Z$ ($m\ge 0$, where $\Z/0\Z=\Z$) on $U=\alpha(L)\le X$, where $U$ is finitely generated but $\ker\lambda$ need not be when $m=0$. Representing $U$ by its finite based folded Stallings graph over $\{x,y\}$ reduces Theorem~\ref{thm:specified-factor} to the following standalone decision theorem on weighted graphs.

\begin{theorem}\label{thm:weighted-circuits}
Let $\Gamma$ be a finite connected folded graph over $\{x,y\}$ equipped with an integer weight $w(e)\in\Z$ on each oriented edge satisfying $w(\bar{e})=-w(e)$, and let $t\in\Z$.
\begin{enumerate}
\item If $\rk(\pi_1(\Gamma))\le 3$, it is decidable whether $\Gamma$ admits a closed walk (allowing repeated vertices and edges) whose edge label is a cyclically reduced primitive word of $X$ and whose total weight equals $t$.
\item For every integer $m\ge 1$, without any bound on $\rk(\pi_1(\Gamma))$, it is decidable whether $\Gamma$ admits a closed walk whose edge label is a cyclically reduced primitive word of $X$ and whose total weight is congruent to $t$ modulo $m$.
\end{enumerate}
\end{theorem}

Part~(2) of Theorem~\ref{thm:weighted-circuits} tracks pairs of weighted partial maps on $V(\Gamma)$ modulo $m$ under the two positive Sturmian substitutions generating primitive conjugacy classes in $F_2$, recovering a concrete special case of rational-constraint methods in rank two~\cite[Corollary~2.4]{SilvaWeil2010}. For part~(1) a fixed modulus alone loses exact equality of arbitrary integer weights ($m=0$). On incomplete graphs ($\lbrack X:U\rbrack=\infty$), we contract maximal backward Sturmian runs while tracking exact strongly connected edge supports inside the Schreier coset graph: partial injectivity and infinite index force strict edge-count decrease at every alternating switch, and the rank bound $r\le 3$ limits the number of unbounded run-length parameters on any branch to at most $r-1\le 2$ for $r\ge1$, reducing exact weight matching to nonnegative integer solutions of a bilinear Diophantine equation $Aij+Bi+Cj+D=t$. On complete graphs of rank at most three ($\lbrack X:U\rbrack\in\{1,2\}$), degree two is decided by an exact Christoffel sheet-parity identity combined with the Chinese Remainder Theorem.

Theorem~\ref{thm:specified-factor} decides a \emph{given} factor $H$, leaving open how to select $H$ in Theorem~\ref{thm:criterion}. To quantify the complexity of the existential quantifier over proper free factors, we measure each subgroup $H\le E$ by its based Stallings graph size.

\begin{definition}\label{def:factor-complexity}
For a finitely generated subgroup $H\le E=F(x,y,u,v)$, let $\nu(H)\ge 1$ denote the number of vertices of the unique finite connected based folded Stallings core representing $H$ with respect to the ordered ambient basis $(x,y,u,v)$ (so $\nu(\{1\})=1$). For $P\in X^2$, define
\[
  \mu(P)=\inf\bigl\{\,\nu(H) : H<E\text{ a proper free factor},\; D_H(P)\cap\Prim(X)\ne\varnothing\,\bigr\},
\]
with $\mu(P)=\infty$ when no proper free factor of $E$ works for $P$. For $P=(P_1,P_2)\in X^2$, write $|P|=|\red(P_1)|+|\red(P_2)|$ for the sum of freely reduced word lengths over $\{x^{\pm 1},y^{\pm 1}\}$.
\end{definition}

Our third main theorem proves that no fixed finite list of proper free factors suffices to witness membership in $\mathcal{A}$, even on cyclically reduced pairs admitting uniformly short ordinary reductions and even if one preprocesses the input by arbitrary row Nielsen transformations (the subgroup of row transformations generated by row inversions and row multiplications without separate conjugations).

\begin{theorem}\label{thm:linear-lower-bound}
For every integer $N\ge 1$, there exists an explicit pair $P(N)=(P_1(N),P_2(N))\in\mathcal{A}$ of cyclically reduced words in $X$ of total length $|P(N)|=64N+44$ satisfying
\begin{equation}\label{eq:mu-window}
  N < \mu(P(N)) \le 32N+10.
\end{equation}
Moreover:
\begin{enumerate}
\item For every pair $P'$ in the row-Nielsen orbit of $P(N)$ (generated by row inversions and left or right multiplications of one row by the other), one still has $\mu(P')>N$.
\item Each $P(N)$ reduces to $(x,y)$ in at most $19$ elementary ordinary moves in the sense of Definition~\ref{def:moves-readings} (with arbitrary-word conjugation counted as a single move).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:linear-lower-bound} establishes a linear \emph{lower} bound on $\mu(P)$ as a function of $|P|$ along an infinite family in $\mathcal{A}$; it does not determine whether $\mu(P)$ admits a computable \emph{upper} bound in $|P|$. The next proposition and theorem isolate the exact logical status of the unbounded search \emph{with} the unimodularity test and prove that the source-rank threshold $\rk(L)\le 3$ in Theorem~\ref{thm:specified-factor} cannot be raised without colliding with two-relator triviality. Write $\mathcal{B}_{\mathrm{uni}}=\mathcal{B}$ for the set of unimodular pairs $(P_1,P_2)\in X^2$ ($|\Delta(P)|=1$) normally generating $X$.

\begin{proposition}\label{prop:computable-bound}
Membership in $\mathcal{A}$ is decidable on all pairs $P\in X^2$ if and only if there exists a total computable function $f\colon\N\to\N$ such that $\mu(P)\le f(|P|)$ for every $P\in\mathcal{A}$.
\end{proposition}
In particular this concerns the existential reading condition on unimodular pairs. No equivalence with decidability of the bare reading condition on all inputs is asserted.

\begin{theorem}\label{thm:rank-threshold}
There are explicit polynomial-time many-one reductions from $\mathcal{B}$ on unimodular input pairs $P=(P_1,P_2)\in X^2$ ($|\Delta(P)|=1$) to each of the following problems:
\begin{enumerate}
\item For every fixed integer $s\ge 4$, deciding whether $\alpha(\ker\beta)\cap\Prim(X)\ne\varnothing$ for two epimorphisms $\alpha,\beta\colon F_s\twoheadrightarrow X$, with $\beta$ fixed independently of $P$.
\item For every fixed integer $n\ge 3$, deciding whether $D_{H_n}(\widehat{P})\cap\Prim(F_n)\ne\varnothing$ on one fixed corank-one free factor $H_n<F_{2n}$ (independent of $P$) for balanced unimodular $n$-tuples $\widehat{P}\in F_n^n$, where $a_n,b_n\colon F_{2n}\twoheadrightarrow F_n$ are the balanced evaluation and erasure maps on $n$ data letters and $n$ tip letters.
\end{enumerate}
Neither reduction promises that the tuple $\widehat{P}$ normally generates $F_n$.
\end{theorem}

\begin{corollary}\label{cor:conditional-undecidability}
Assume Theorem~B of MacManus and Vankov~\cite{MacManusVankov2026}, which gives an Adian--Rabin family and hence undecidability of triviality for balanced two-generator, two-relator group presentations. Then:
\begin{enumerate}
\item Both decision problems \textup{(1)} (for every fixed $s\ge 4$) and \textup{(2)} (on the fixed corank-one free factor $H_n<F_{2n}$ for every fixed $n\ge 3$) in Theorem~\ref{thm:rank-threshold} are undecidable.
\item Existence of a total computable upper bound $f$ on $\mu(P)$ as in Proposition~\ref{prop:computable-bound} would imply $\mathcal{A}\ne\mathcal{B}$, refuting the ordinary rank-two Andrews--Curtis conjecture.
\end{enumerate}
\end{corollary}

No upper bound $f$ as in Proposition~\ref{prop:computable-bound} is constructed in this paper, and both the unbounded existential factor search and the ordinary and stable Andrews--Curtis conjectures remain open.

\subsection{Context and relation to prior work}\label{subsec:literature}

The pair $(b,a)$ in~\eqref{eq:ab-maps} is precisely a Mihailova map in Craggs's terminology~\cite[\S1, p.~104]{Craggs1979}. Reading relators from the second images of a first-coordinate killed block is classical. Compare also the Rapaport criterion via invertible respellings and the comparison of normalized free splitting homomorphisms in~\cite[Theorems~2.8 and~4.3]{Craggs1979}. The latter gives $Q^*$-equivalence under a restriction on the source automorphism preserving the subgroup on the first block. Below we need ordinary ordered row moves for a fixed epimorphism with arbitrary changes of its adapted basis. We give a direct folding argument in Lemma~\ref{lem:adapt} and make no priority claim for adapted presentations. For surface groups compare Kharlampovich and Vdovina~\cite[\S1.2, Theorem~1.3 and Proposition~1.10]{KharlampovichVdovina2026}. Our argument uses Stallings folding~\cite{Stallings1983,KapovichMyasnikov2002}, Nielsen reduction, and held-row corrections (compare~\cite[\S1.2]{PanteleevUshakov2019}). The primitive-relator finish parallels~\cite[Corollary~2.1]{MyasnikovMyasnikovShpilrain2002}, where triviality of the presented group is assumed. Here we use unimodularity once a primitive row is available.

On the algorithmic side, Silva and Weil~\cite[Remark~3.3 and Corollary~3.4]{SilvaWeil2008} gave an inverse-automaton characterization of free factors via vertex identifications with rank increasing by one after folding, which we combine with rank verification to validate a supplied proper free-factor basis. In a sequel, Silva and Weil~\cite[Corollary~2.4, Proposition~3.2]{SilvaWeil2010} proved decidability of whether a rational subset (in particular, a finitely generated subgroup) of $F_2$ contains a primitive element of $F_2$, resting on the classical Sturmian and Christoffel description of rank-two primitives due to Nielsen~\cite{Nielsen1917}, Osborne and Zieschang~\cite{OsborneZieschang1981}, Cohen, Metzler, and Zimmermann~\cite{CohenMetzlerZimmermann1981}, and Kassel and Reutenauer~\cite[Theorem~3.2, Corollary~3.3]{KasselReutenauer2007}; see also Berstel, Lauve, Reutenauer, and Saliola~\cite[\S 5.2, Theorems~5.2--5.3]{BerstelEtAl2009}. That rational-constraint framework directly covers finite-modulus congruence constraints ($m>0$ in Theorem~\ref{thm:weighted-circuits}(2)). By contrast, when $m=0$ and $\beta(L)\cong\Z$, the subgroup $\alpha(\ker\beta)=\ker\lambda$ (for $\lambda\colon U\to\Z$) is an infinitely generated normal subgroup of $U$ whenever $\rk(U)\ge 2$ and $\lambda\ne 0$, as is seen in a basis where the character is nonzero on just one letter $a_0$. Indeed, the cyclic cover has a loop for a second letter $b_0$ at every vertex, and the words $a_0^i b_0 a_0^{-j}$ for $i,j\ge 0$ belong to the kernel exactly when $i=j$. Thus even membership on reduced words in that basis is nonregular. Theorem~\ref{thm:weighted-circuits}(1) resolves this non-regular integer constraint up to rank three by exploiting partial injectivity at infinite index to bound the number of independent pumping parameters by $r-1\le 2$ at positive rank, and by an explicit Christoffel parity calculation at index two.

Kapovich~\cite[Open Problem~1.3]{Kapovich2026} asks about polynomial time for primitivity of a \emph{single} straight-line program in fixed rank at least three. A test for specified words also applies in our one-killed-letter case, and a finite-list basis test can help validate a supplied factor. Even uncompressed inputs here can impose an infinite kernel condition. For example, take $\alpha=\mathrm{id}_X$ and $\beta=\exp_x$ with target $\Z$. The general kernel question requires a way to find candidates or certify that there are none. Finding a suitable factor when none is supplied is a further question (Proposition~\ref{prop:computable-bound}).

Finally, all proofs in Sections~\ref{sec:lifting}--\ref{sec:size-bounds}, as well as Proposition~\ref{prop:computable-bound} and the explicit reductions of Theorem~\ref{thm:rank-threshold} (which use Schreier bases and Grushko's rank theorem~\cite{Grushko1940,KapovichWeidmannMyasnikov2005}), are completely unconditional. Only Corollary~\ref{cor:conditional-undecidability} invokes Theorem~B of the December 2026 preprint of MacManus and Vankov~\cite{MacManusVankov2026}, which is isolated explicitly as an external hypothesis. Compare also their Corollary~D on bounds for move counts. Our parameter counts vertices in a factor core.

\section{Methodology}\label{sec:methods}

This work is part of a project directed by Fereydoun Memarzanjany. The following describes the roles recorded in the project materials.

AI systems contributed to the mathematics, literature work, software and writing.
\begin{enumerate}
\item OpenAI GPT-6.3 Astra (version~6.3 via Codex) developed the project drafts of the adapted-list comparison, the criterion for normally generating pairs and the incomplete-graph run contraction in December 2026. Work on 1 January 2027 (recorded as Astra Ultra) extended the criterion to arbitrary pairs with the determinant test, treated homomorphisms of source rank at most three including complete double covers, and gave the size family and the higher-rank reductions. It included prototype Python code and tests.
\item Google Gemini~4 Carbon (version~4, high reasoning effort) prepared the preceding unified manuscript, worked on literature and proof checks, expanded the swap, fold comparisons, witness counts and $19$-move reduction, and ran additional Python checks using the inherited solver. The table describes the two labeled graphs used in Proposition~\ref{prop:ak2}.
\item Two further OpenAI GPT-6.3 Astra sessions (version~6.3 via Codex, maximum reasoning effort) reviewed successive drafts and checked the literature. The first revised the abstract quantifier, the prefix and diamond arguments, and the subgroup and sign tests in Proposition~\ref{prop:ak2}, and added finite checks. The second checked the revised proofs, tested the folding argument on small graphs and corrected the description of the swap in Section~\ref{sec:checks}.
\end{enumerate}

\emph{Scope and access.} Section~\ref{sec:checks} describes finite tests using Python~3.12.3 and the scope of related Lean developments. The scripts and research records are private project materials. The proofs in Sections~\ref{sec:lifting}--\ref{sec:higher} require no data files, search cutoff or program output. Corollary~\ref{cor:conditional-undecidability} assumes the stated external input. No Lean verification of this manuscript is claimed.

\section{Subgroup intersections, primitive lifts, and adapted lists}\label{sec:lifting}

We use standard covering-graph and Stallings-folding representations of subgroups of free groups throughout~\cite[\S\S3--4]{Stallings1983}, \cite[\S\S3--6]{KapovichMyasnikov2002}. Fix a free basis $\mathcal{B}$ of a free group $F$, and let $R_{\mathcal{B}}$ be the single-vertex bouquet of directed circles indexed by $\mathcal{B}$. Every subgroup $U\le F$ corresponds to a connected based covering graph $(\widetilde{\Gamma},*)\to (R_{\mathcal{B}},*)$ with $\pi_1(\widetilde{\Gamma},*)=U$ under label reading; when $U$ is finitely generated, pruning all hanging trees away from $*$ yields its finite connected based folded Stallings core. Recall that an oriented graph over $\mathcal{B}$ is \emph{folded} if at every vertex and for every signed letter $z\in\mathcal{B}^{\pm 1}$, at most one outgoing edge carries label $z$.

\begin{lemma}\label{lem:ambient-primitive}
Let $F$ be a free group and $U\le F$ be any subgroup.
\begin{enumerate}
\item If $w\in U\cap\Prim(F)$, then $w\in\Prim(U)$.
\item If $K$ is a free factor of $F$ and $g\in F$, then $U\cap gKg^{-1}$ is a free factor of $U$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), extend $w\in\Prim(F)$ to a free basis $\mathcal{B}$ of $F$, and form the based covering graph $(\widetilde{\Gamma},*)$ of $R_{\mathcal{B}}$ corresponding to $U$. Because $w\in U$ and $w\in\mathcal{B}$, lifting the one-edge loop $w$ at the basepoint of $R_{\mathcal{B}}$ produces a single directed edge $e_w$ from $*$ to $*$ in $\widetilde{\Gamma}$. Every maximal tree $T$ of $\widetilde{\Gamma}$ is acyclic and therefore omits the loop $e_w$. Consequently, $e_w$ is a non-tree chord of $\widetilde{\Gamma}\setminus T$ whose fundamental loop based at $*$ along $T$ is $w$ itself, so $w$ belongs to the Schreier free basis of $U=\pi_1(\widetilde{\Gamma},*)$ determined by $T$.

For~(2), since $K$ is a free factor of $F$, so is its conjugate $K'=gKg^{-1}$ (conjugating a split basis of $F$ by $g$). Choose a free basis $\mathcal{B}=\mathcal{B}_{K'}\sqcup\mathcal{B}''$ of $F$ such that $\mathcal{B}_{K'}$ is a free basis of $K'$. Let $(\widetilde{\Gamma},*)$ be the covering graph of $R_{\mathcal{B}}$ for $U$, and let $\widetilde{\Gamma}_{K'}$ be the connected component of $*$ in the subgraph of $\widetilde{\Gamma}$ retaining only edges with labels in $\mathcal{B}_{K'}^{\pm 1}$. A freely reduced word over $\mathcal{B}$ lifts to a closed walk at $*$ in $\widetilde{\Gamma}_{K'}$ if and only if it belongs to $U$ and uses only letters of $\mathcal{B}_{K'}^{\pm 1}$, so $\pi_1(\widetilde{\Gamma}_{K'},*)=U\cap K'$. Choose a spanning tree $T_{K'}$ of $\widetilde{\Gamma}_{K'}$. Because $\widetilde{\Gamma}_{K'}$ is a connected induced-component subgraph for $\mathcal{B}_{K'}$ inside the connected graph $\widetilde{\Gamma}$, contracting $\widetilde{\Gamma}_{K'}$ to a single vertex and lifting a spanning tree of the quotient extends $T_{K'}$ to a spanning tree $T$ of $\widetilde{\Gamma}$ such that for every vertex $v\in V(\widetilde{\Gamma}_{K'})$, the unique simple $T$-path from $*$ to $v$ lies entirely in $T_{K'}$. The Schreier chords in $\widetilde{\Gamma}_{K'}\setminus T_{K'}$ then form a free basis of $U\cap K'$ that is a subset of the Schreier free basis of $U$ given by all chords in $\widetilde{\Gamma}\setminus T$. Hence $U\cap K'$ is a free factor of $U$.
\end{proof}

Let $f\colon G\to Q$ be a homomorphism between finite-rank free groups. By Nielsen's subgroup and reduction theorem~\cite{Nielsen1924} (see also~\cite[pp.~18--19]{LintonNybergBrodda2025}), the image $f(G)\le Q$ is free of rank $m\le\rk(G)$, and there exists an \emph{$f$-adapted free basis} $(r_1,\dots,r_k,c_1,\dots,c_m)$ of $G$ ($k=\rk(G)-m$) such that $f(r_1)=\dots=f(r_k)=1$ and $(f(c_1),\dots,f(c_m))$ is a free basis of $f(G)$. Notice that if $\mathcal{B}_0$ is any prescribed free basis of $f(G)$, applying Nielsen transformations to $(c_1,\dots,c_m)$ alone turns $(f(c_1),\dots,f(c_m))$ into $\mathcal{B}_0$ without altering the \emph{killed list} $(r_1,\dots,r_k)$, and $\ker f=\nc{r_1,\dots,r_k}_G$. For an effective construction, compute the image basis from a spanning tree in the folded core, then enumerate finite sequences of elementary Nielsen moves on a source basis until its image is the required list of identities followed by this basis. Equality of image words is decidable and existence ensures termination.

\begin{lemma}\label{lem:lift}
Let $\alpha\colon L\to A$ and $\beta\colon L\to B$ be homomorphisms of finite-rank free groups with common domain $L$, and set $U=\alpha(L)\le A$. Suppose that either
\[
  \rk(\beta(L))\le 1\qquad\text{or}\qquad \rk(L)-\rk(\beta(L))\le 1.
\]
Then every element $w\in\alpha(\ker\beta)\cap\Prim(U)$ admits a preimage $p\in\Prim(L)\cap\ker\beta$ satisfying $\alpha(p)=w$.
\end{lemma}
\begin{proof}
Suppose first that $\rk(\beta(L))\le 1$. Because $\beta(L)\le B$ is a free group of rank $0$ or $1$, $\beta(L)$ is abelian. Since $w\in\Prim(U)$, we have $u=\rk(U)\ge 1$ and $w$ extends to a free basis $(w_1,\dots,w_u)$ of $U$ with $w_1=w$. Choose an $\alpha$-adapted free basis $(l_1,\dots,l_s,c_1,\dots,c_u)$ of $L$, where $\alpha(l_j)=1$ for $1\le j\le s$ and $(\alpha(c_1),\dots,\alpha(c_u))=(w_1,\dots,w_u)$. By hypothesis $w\in\alpha(\ker\beta)$, so there exists $z\in\ker\beta$ with $\alpha(z)=w=\alpha(c_1)$. Then $c_1^{-1}z\in\ker\alpha=\nc{l_1,\dots,l_s}_L$. Applying $\beta$ and using $\beta(z)=1$ together with commutativity of $\beta(L)$ gives
\[
  \beta(c_1)^{-1}=\beta(c_1^{-1}z)\in\beta\bigl(\nc{l_1,\dots,l_s}_L\bigr)=\langle\beta(l_1),\dots,\beta(l_s)\rangle\le\beta(L),
\]
because $\beta(g l_j^{\pm 1} g^{-1})=\beta(l_j)^{\pm 1}$ for all $g\in L$. Thus there is a word $k\in\langle l_1,\dots,l_s\rangle$ (with $k=1$ if $s=0$) such that $\beta(k)=\beta(c_1)^{-1}$. Put $p=c_1 k$. Since $k$ lies in the subgroup generated by the remaining basis letters $l_1,\dots,l_s$, right-multiplying $c_1$ by $k$ yields a free basis $(p,l_1,\dots,l_s,c_2,\dots,c_u)$ of $L$, so $p\in\Prim(L)$. Moreover, $\beta(p)=\beta(c_1)\beta(k)=1$ and $\alpha(p)=\alpha(c_1)\alpha(k)=w\cdot 1=w$.

Write $r=\rk(L)$. Suppose next that $\rk(L)-\rk(\beta(L))\le 1$. If $\rk(L)-\rk(\beta(L))=0$, then an adapted basis for $\beta\colon L\twoheadrightarrow\beta(L)$ has empty killed list, so $\beta$ is injective, $\alpha(\ker\beta)=\{1\}$, and $\alpha(\ker\beta)\cap\Prim(U)=\varnothing$, making the statement vacuous. If $\rk(L)-\rk(\beta(L))=1$, choose a $\beta$-adapted free basis $(p_0,d_1,\dots,d_{r-1})$ of $L$ with $\beta(p_0)=1$. Then $p_0\in\Prim(L)\cap\ker\beta$ and $\ker\beta=\nc{p_0}_L$, whence $\alpha(\ker\beta)=\nc{\alpha(p_0)}_U$ by surjectivity of $\alpha\colon L\twoheadrightarrow U$. Let $w\in\nc{\alpha(p_0)}_U\cap\Prim(U)$, and extend $w$ to a free basis $(w,w_2,\dots,w_u)$ of $U$. Let $q\in U$ be a cyclically reduced conjugate of $\alpha(p_0)$ with respect to $(w,w_2,\dots,w_u)$, say $\alpha(p_0)=g_0 q g_0^{-1}$ with $g_0\in U$, so $\nc{\alpha(p_0)}_U=\nc{q}_U$. If $q$ involved any basis letter $w_i$ with $i\ge 2$, then by Magnus's Freiheitssatz~\cite[\S1]{Magnus1930} (see also~\cite[Theorem~1.3.1]{LintonNybergBrodda2025}), the subgroup $\langle w\rangle$ omitting $w_i$ would embed injectively into $U/\nc{q}_U$, contradicting $w\in\nc{q}_U$ and $w\ne 1$. To apply the theorem in the formulation using all letters of the alphabet, split off the unused basis letters as a free factor of the quotient. If $w$ itself is unused, it already survives in that factor. Hence $q=w^m$ for some $m\in\Z$. In $U/\nc{w^m}_U\cong (\Z/|m|\Z)*F(w_2,\dots,w_u)$, the generator $w$ vanishes if and only if $|m|=1$, so $q=w^{\varepsilon}$ with $\varepsilon\in\{\pm 1\}$. Thus $w=g_0^{-1}\alpha(p_0)^{\varepsilon}g_0$. Lifting $g_0\in U=\alpha(L)$ to $\tilde{g}_0\in L$ with $\alpha(\tilde{g}_0)=g_0$ and setting $p=\tilde{g}_0^{-1}p_0^{\varepsilon}\tilde{g}_0$ gives $p\in\Prim(L)\cap\ker\beta$ (since $\Prim(L)$ is closed under inversion and conjugation and $\ker\beta\trianglelefteq L$) with $\alpha(p)=w$.
\end{proof}

\subsection{Comparing adapted lists}\label{subsec:adapted}

Before comparing adapted bases of an arbitrary free epimorphism, we record the derived operations available from the three elementary ordinary moves of Definition~\ref{def:moves-readings}. These require no ambient group freeness.

\begin{lemma}\label{lem:derived-moves}
Let $G$ be any group and $k\ge 1$. Under ordinary moves in $G^k$:
\begin{enumerate}
\item For $k\ge 2$ and distinct indices $i\ne j$, one may replace $R_i$ by $R_i R_j^{-1}$, $R_j R_i$, or $R_j^{-1} R_i$ while leaving every other entry unchanged, and one may swap $R_i$ and $R_j$ using only inversions and right multiplications.
\item For $k\ge 2$, any proper subset of held indices $I\subsetneq\{1,\dots,k\}$, any index $j\notin I$, and any element $z\in\nc{\{R_i : i\in I\}}_G$, one may replace $R_j$ by $R_j z$ (or $z R_j$) while leaving every entry $R_s$ ($s\ne j$) unchanged at the end of the sequence.
\item For any group homomorphism $\varphi\colon G\to T$, if two $k$-tuples $R,R'\in G^k$ are related by ordinary moves in $G$, then $(\varphi(R_1),\dots,\varphi(R_k))$ and $(\varphi(R'_1),\dots,\varphi(R'_k))$ are related by ordinary moves in $T$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), fix $i\ne j$ and write $(r,s)=(R_i,R_j)$ with all other coordinates untouched. Inverting $s\mapsto s^{-1}$, right-multiplying $r\mapsto r s^{-1}$, and inverting $s^{-1}\mapsto s$ implements $r\mapsto r s^{-1}$. Inverting $r\mapsto r^{-1}$, applying $r^{-1}\mapsto r^{-1}s$ (respectively $r^{-1}s^{-1}$), and inverting back implements $r\mapsto s^{-1}r$ (respectively $s r$). The eight-step sequence of pure inversions and right multiplications
\begin{equation}\label{eq:swap}
\begin{aligned}
  (r,s) &\mapsto (r^{-1},s) \mapsto (r^{-1},s^{-1}) \mapsto (r^{-1}s^{-1},s^{-1}) \mapsto (sr,s^{-1}) \\
        &\mapsto (sr,s^{-1}sr)=(sr,r) \mapsto (sr,r^{-1}) \mapsto (srr^{-1},r^{-1})=(s,r^{-1}) \mapsto (s,r)
\end{aligned}
\end{equation}
swaps $r$ and $s$ without conjugations.

For~(2), write $z=\prod_{t=1}^M g_t R_{i_t}^{\varepsilon_t} g_t^{-1}$ with $i_t\in I$, $\varepsilon_t\in\{\pm 1\}$, and $g_t\in G$. For each factor $g_t R_{i_t}^{\varepsilon_t} g_t^{-1}$ in turn, since $i_t\ne j$, conjugate row $i_t$ by $g_t$, invert row $i_t$ if $\varepsilon_t=-1$, right-multiply row $j$ by row $i_t$, undo the optional inversion on row $i_t$, and conjugate row $i_t$ by $g_t^{-1}$ to restore $R_{i_t}$ (compare~\cite[\S1.2]{PanteleevUshakov2019}). Left multiplication $z R_j = R_j (R_j^{-1} z R_j)$ reduces to the right-hand case since $R_j^{-1}z R_j\in\nc{\{R_i : i\in I\}}_G$.

Assertion~(3) is immediate because $\varphi$ carries inversions to inversions, right multiplications to right multiplications, and conjugation by $g\in G$ to conjugation by $\varphi(g)\in T$.
\end{proof}

The hypothesis in Lemma~\ref{lem:adapt} is that both lists come from adapted bases of the same epimorphism.

\begin{lemma}\label{lem:adapt}
Let $f\colon G\twoheadrightarrow Q$ be an epimorphism of finite-rank free groups with $k=\rk(G)-\rk(Q)\ge 1$. The killed lists of any two $f$-adapted free bases of $G$ are related by ordinary moves in $G^k$. Consequently, for every homomorphism $\varphi\colon G\to T$, their $\varphi$-images are related by ordinary moves in $T^k$.
\end{lemma}
\begin{proof}
Fix a reference free basis $\mathcal{B}_Q=(q_1,\dots,q_m)$ of $Q$, where $m=\rk(Q)$. Consider finite connected based graphs $(\Gamma,v_0)$ equipped with:
\begin{itemize}
\item a \emph{marking}, meaning an isomorphism $\mu\colon\pi_1(\Gamma,v_0)\xrightarrow{\sim} G$; and
\item an edge labeling $\ell$ assigning to each oriented edge $e$ of $\Gamma$ either a signed letter in $\mathcal{B}_Q^{\pm 1}$ or the empty word $\varepsilon$, with $\ell(\bar{e})=\ell(e)^{-1}$ ($\varepsilon^{-1}=\varepsilon$), such that reading $\ell$ on based loops satisfies $\ell_*=f\circ\mu\colon\pi_1(\Gamma,v_0)\twoheadrightarrow Q$.
\end{itemize}

Define two classes of elementary graph reductions $q\colon (\Gamma,v_0)\to (\Gamma',v'_0)$, each reducing the number of unoriented edges by one and preserving $\ell'_*\circ q_*=\ell_*$:
\begin{enumerate}
\item \emph{Empty-edge contraction/deletion:} select an unoriented edge $\{e,\bar{e}\}$ with $\ell(e)=\varepsilon$. If $o(e)\ne t(e)$, contract $\{e,\bar{e}\}$ to a single vertex; then $q_*$ is an isomorphism (rank drop $0$, no element recorded). If $o(e)=t(e)=v$ is a loop, delete $\{e,\bar{e}\}$, choose an access path $\gamma$ in $\Gamma'$ from $v_0$ to $v$, and record $\rho=[\gamma e\bar{\gamma}]\in\pi_1(\Gamma,v_0)$. Extending a spanning tree of $\Gamma'$ shows that $\rho\in\Prim(\pi_1(\Gamma,v_0))\cap\ker\ell_*$ belongs to a $q_*$-adapted basis with $\ker q_*=\nc{\rho}$ (rank drop $1$).
\item \emph{Same-label fold:} select two distinct oriented edges $e_1\ne e_2$ with $o(e_1)=o(e_2)=v$ and $\ell(e_1)=\ell(e_2)\in\mathcal{B}_Q^{\pm 1}$ (note $e_2\ne\bar{e}_1$ because $\ell(\bar{e}_1)=\ell(e_1)^{-1}\ne\ell(e_1)$), and identify $e_1$ with $e_2$ and $t(e_1)$ with $t(e_2)$. Paths in the quotient lift after inserting $\bar e_1e_2$ or its inverse whenever consecutive lifts disagree at the two identified endpoints, including at the basepoint. These inserted paths project to backtracks. Thus $q_*$ is onto. If $t(e_1)\ne t(e_2)$, one edge and one vertex are lost. The epimorphism has equal finite ranks and is an isomorphism by the adapted basis argument. If $t(e_1)=t(e_2)=w$, rank drops by one. For an access path $\gamma$ from $v_0$ to $v$ record $\rho=[\gamma e_1\bar e_2\bar\gamma]$. For $w\ne v$ take a spanning tree containing $e_2$ and use tree access. Then $\rho$ is the chord for $e_1$ and all other chords give a basis downstairs. For $w=v$ replace the first loop chord by its Nielsen difference with the second. Again the remaining chords form a basis downstairs. Changing access conjugates $\rho$, and conjugating the entire adapted basis gives another adapted basis. Thus $\rho\in\Prim(\pi_1(\Gamma,v_0))\cap\ker\ell_*$ and $\ker q_*=\nc{\rho}$.
\end{enumerate}

Every maximal sequence $\Gamma=\Gamma_0\xrightarrow{q_1}\Gamma_1\to\dots\xrightarrow{q_N}\Gamma_N$ terminates because $|E(\Gamma)|$ drops at each step. At termination, $\Gamma_N$ has no $\varepsilon$-edges and is folded over $\mathcal{B}_Q$, so $\ell_N$ immerses $\Gamma_N$ into the $m$-petal rose $R_{\mathcal{B}_Q}$ and $\ell_{N,*}\colon\pi_1(\Gamma_N,v_N)\to Q$ is injective~\cite[\S 4]{KapovichMyasnikov2002}. Since $\ell_{0,*}$ is surjective and each $q_{j,*}$ is surjective, $\ell_{N,*}$ is an isomorphism of rank $m$, so the total number of rank-one drops in every complete sequence from $\Gamma$ is $\rk(G)-m=k$. Lifting the $k$ recorded loops in order through the prefix epimorphisms to $\pi_1(\Gamma_0)\cong G$ produces an ordered $k$-tuple in $G^k$.

The lifts through any prefix normally generate its kernel. Indeed at each step a rank-preserving map is an isomorphism, and the preimage of a normal closure under an epimorphism is normally generated by its kernel and lifts of the given generators. Changing access to a recorded loop conjugates it in the current group. First lift this conjugator through the prefix epimorphism and conjugate the corresponding row upstairs, inverting it as well if its orientation changed. Only \emph{then} do the two lifts agree modulo the normal closure of earlier rows. For a nonempty earlier list correct the difference by Lemma~\ref{lem:derived-moves}(2), and for an empty list they agree exactly. More generally any ordinary equivalence of suffix lists downstairs lifts with the prefix rows fixed. Lift each conjugator, apply the indicated moves on the suffix, then correct each row modulo the prefix kernel.

We prove independence of complete reduction lists, up to ordinary moves in the starting fundamental group, by induction on the number of edges. This assertion works for every graph with a surjective label map, including graphs after a rank drop. A terminal graph has empty list. For identical first reductions use the induction hypothesis downstairs and the lifting argument above. This includes folding the same pair of parallel edges from opposite endpoints, since the quotient is identical and the recorded loops are signed conjugates. For two other first reductions $\mathrm{op}_1,\mathrm{op}_2$, the operations either act on disjoint sets of unoriented edges or are two folds sharing one unoriented edge $\{e_2,\bar{e}_2\}$: either with matching orientation ($e_1\sim e_2$ and $e_2\sim e_3$ from a common origin $v$ with label $x$) or with opposite orientation ($e_1\sim e_2$ from $v$ with label $x$, and $\bar{e}_2\sim e_4$ from $t(e_2)$ with label $x^{-1}$, where $\{e_4,\bar{e}_4\}\ne\{e_1,\bar{e}_1\}$). In these cases, each operation remains valid after the other and both orders identify the exact same vertices and edges (in the shared-edge cases identifying $e_1\sim e_2\sim e_3$ or $e_1\sim e_2\sim\bar{e}_4$ with consistent orientations), yielding the identical two-step quotient $Q_{12}\colon\Gamma\to\Gamma''$. Because each single step drops rank by $0$ or $1$, the total rank drop $r_{12}=\rk(\Gamma)-\rk(\Gamma'')$ lies in $\{0,1,2\}$:
\begin{itemize}
\item If $r_{12}=0$, both two-step prefixes record the empty list.
\item If $r_{12}=1$, each order consists of one rank-zero isomorphism and one rank-one drop, hence lifts a single element in $\Prim(\pi_1(\Gamma))$ normally generating $\ker(Q_{12,*})$. By the Freiheitssatz argument of Lemma~\ref{lem:lift} applied to $\mathrm{id}\colon\pi_1(\Gamma)\to\pi_1(\Gamma)$ and $Q_{12,*}$, the two primitive generators of $\ker(Q_{12,*})$ are signed conjugates in $\pi_1(\Gamma)$, hence related by inversion and conjugation.
\item If $r_{12}=2$ (which forces $k\ge 2$), both $\mathrm{op}_1$ and $\mathrm{op}_2$ must already drop rank by $1$ on $\Gamma$, recording $\rho_1,\rho_2\in\pi_1(\Gamma)$. When $\mathrm{op}_1$ is performed first ($q_1\colon\Gamma\to\Gamma_1$), the image $q_{1,*}(\rho_2)$ is, up to inversion, conjugate in $\pi_1(\Gamma_1)$ to the loop recorded by $\mathrm{op}_2$ at the second step, so lifting the second step yields $(\rho_1,\rho_2)$ up to inversion or conjugation of row~$2$ and held-row correction modulo $\nc{\rho_1}$. Symmetrically, performing $\mathrm{op}_2$ first yields $(\rho_2,\rho_1)$ up to ordinary moves, and the swap~\eqref{eq:swap} connects $(\rho_1,\rho_2)$ to $(\rho_2,\rho_1)$.
\end{itemize}
Choose a common completion from $\Gamma''$ and use the same lifts of its rows along the identical two-step quotient. The prefix moves above leave those rows fixed. By induction on each smaller first quotient, any continuation there is equivalent to taking the residual second step and this completion. Lifting these equivalences with the first rows held proves the assertion.

Finally, associate to each ordered free basis $B=(g_1,\dots,g_d)$ of $G$ the marked bouquet $\Gamma(B)$ whose $i$-th petal at $v_0$ (marked $g_i$) consists of an initial empty edge $e_{i,0}$ ($\ell(e_{i,0})=\varepsilon$) followed by the freely reduced word $w_i$ in $\mathcal{B}_Q^{\pm 1}$ representing $f(g_i)$. Permuting $B$ leaves $\Gamma(B)$ unchanged; inverting $g_1\mapsto g_1^{-1}$ reverses the $1$-st petal, and when $w_1\ne\varepsilon$, contracting the non-loop empty edge $e_{1,0}$ in both bouquets yields the identical marked graph (while for $w_1=\varepsilon$ it simply inverts the single empty loop $e_{1,0}$). For an elementary Nielsen product $B'=(g_1 g_2,g_2,g_3,\dots,g_d)$, form the intermediate marked graph $\widehat{\Gamma}$ by replacing the $1$-st petal of $\Gamma(B')$ with the concatenated cycle $e_{1,0}\cdot w_1\cdot e_{\mathrm{seam}}\cdot w_2$ ($\ell(e_{\mathrm{seam}})=\varepsilon$), marked $g_1 g_2$:
\begin{itemize}
\item \emph{Comparing $\widehat{\Gamma}$ with $\Gamma(B')$:} Contract the non-loop empty edge $e_{\mathrm{seam}}$, then fold any cancelling adjacent pairs at the $w_1\cdot w_2$ junction from the middle outward. Because $e_{1,0}$ separates $v_0$ from the start of $w_1$, every such fold has distinct outer endpoints and drops rank by $0$, leaving $\Gamma(B')$ with a single hanging path $H_z$ attached at one vertex. Running a complete reduction on $\Gamma(B')$ drops the fundamental-group rank to $m=\rk(Q)$ while preserving surjectivity onto $Q$. Here $H_z$ is empty if there is no cancellation. Surjectivity onto $Q$ requires rank at least $m$ by abelianization. Thus no subsequent fold absorbing $H_z$ can drop the rank, and hence completing the reduction on $H_z$ adds zero recorded elements, so $\widehat{\Gamma}$ and $\Gamma(B')$ yield identical lists.
\item \emph{Comparing $\widehat{\Gamma}$ with $\Gamma(B)$:} If $w_2\ne\varepsilon$, fold the terminal $w_2$-segment of petal~$1$ in $\widehat{\Gamma}$ backwards from $v_0$ against the $w_2$-segment of petal~$2$; because $e_{\mathrm{seam}}$ and $e_{2,0}$ separate the two $w_2$-starts from $v_0$ and from each other, all $|w_2|$ folds have distinct endpoints (rank drop $0$), and then contracting the non-loop empty edges $e_{2,0}$ and $e_{\mathrm{seam}}$ (rank drop $0$) produces the exact graph and marking obtained from $\Gamma(B)$ by contracting the single non-loop empty edge $e_{2,0}$ (since petal~$1$ now traverses $(e_{1,0} w_1)$ followed by petal~$2$, representing $g_1\cdot g_2$). If $w_2=\varepsilon$, petal~$2$ is a single empty loop marked $g_2$ in both $\Gamma(B)$ and $\widehat{\Gamma}$; deleting it first records $g_2$ as row~$1$ in both lists, and contracting $e_{\mathrm{seam}}$ in $\widehat{\Gamma}$ leaves identical remaining graphs whose markings differ only by $g_1\mapsto g_1 g_2$, which alters subsequent lifted rows only modulo $\nc{g_2}_G$ (cleared by held row~$1$).
\end{itemize}
Because elementary Nielsen transformations connect all free bases of $G$~\cite{Nielsen1924} (see also~\cite[pp.~18--19]{LintonNybergBrodda2025}), $\Gamma(B)$ yields the same ordinary equivalence class in $G^k$ for every basis $B$. Evaluating on an $f$-adapted basis $B_{\mathrm{ad}}=(r_1,\dots,r_k,c_1,\dots,c_m)$ with $f(r_i)=1$ and $f(c_j)=q_j$—by deleting its $k$ empty loops first and contracting $e_{k+1,0},\dots,e_{d,0}$ to $R_{\mathcal{B}_Q}$—produces $(r_1,\dots,r_k)$ directly. Lemma~\ref{lem:derived-moves}(3) gives the target statement.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:criterion}}\label{subsec:proof-criterion}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
\emph{\textup{(1)} $\implies$ \textup{(3)}.} Suppose $P\in\mathcal{A}$, and choose a sequence of ordinary moves in $X$ carrying $(P_1,P_2)$ to $(x,y)$. Because row inversions and row multiplications multiply $M(R)$ on the left by matrices in $\GL_2(\Z)$ while row conjugations preserve $M(R)$, we have $|\Delta(P)|=|\det I_2|=1$. Lift the move sequence step by step to pairs $(U_t,V_t)\in E^2$ starting from $(U_0,V_0)=(u,v)$ by performing inversions and right multiplications directly on $(U_t,V_t)$ and performing each conjugation by $g\in X$ as conjugation by the identical word $g\in F(x,y)\le E$. At each step, $(x,y,U_t,V_t)$ remains a free basis of $E$ (conjugation of $U_t$ or $V_t$ by $g\in\langle x,y\rangle$ is a composition of elementary multiplications by $x^{\pm 1},y^{\pm 1}$ fixing $x,y$), $b(U_t)=b(V_t)=1$, and $(a(U_t),a(V_t))$ equals the $t$-th pair in $X^2$. At the terminal step $T$, $p=U_T$ belongs to the free basis $(x,y,U_T,V_T)$ of $E$, lies in $\ker b$, and satisfies $a(p)=x\in\Prim(X)$.

\emph{\textup{(3)} $\implies$ \textup{(2)} with prescribed rank.} Given $p\in\Prim(E)\cap\ker b$ with $a(p)\in\Prim(X)$, extend $p$ to a free basis $(p,e_2,e_3,e_4)$ of $E$. For any prescribed $r\in\{1,2,3\}$, the subgroup $H_r=\langle p,e_2,\dots,e_r\rangle$ is a proper free factor of $E$ of rank $r$ with $a(p)\in a(H_r\cap\ker b)\cap\Prim(X)=D_{H_r}(P)\cap\Prim(X)\ne\varnothing$.

\emph{Within-factor lifting and \textup{(2)} $\implies$ \textup{(3)}.} Let $H<E$ be any proper free factor of $E$ that works for $P$, and let $w\in D_H(P)\cap\Prim(X)$ be arbitrary. Since $1\notin\Prim(X)$, we have $1\le\rk(H)\le 3$. Consider $\alpha=a|_H\colon H\to X$ and $\beta=b|_H\colon H\to X$, and put $U=\alpha(H)\le X$. Because $w\in D_H(P)=\alpha(\ker\beta)\subseteq U$ and $w\in\Prim(X)$, Lemma~\ref{lem:ambient-primitive}(1) gives $w\in\Prim(U)$. Observe that the inequalities $\rk(\beta(H))\ge 2$ and $\rk(H)-\rk(\beta(H))\ge 2$ cannot hold simultaneously when $\rk(H)\le 3$, as their sum would force $\rk(H)\ge 4$. Hence at least one hypothesis of Lemma~\ref{lem:lift} holds for $(\alpha,\beta)$ on $L=H$, yielding $p\in\Prim(H)\cap\ker\beta=\Prim(H)\cap\ker b$ with $a(p)=w$. This proves the final claim of Theorem~\ref{thm:criterion}. Moreover, because $H$ is a free factor of $E$, extending a free basis of $H$ containing $p$ to a free basis of $E$ shows $p\in\Prim(E)\cap\ker b$, establishing~(3).

\emph{\textup{(3)} $\implies$ \textup{(1)}.} Suppose $|\Delta(P)|=1$ and $p\in\Prim(E)\cap\ker b$ satisfies $a(p)\in\Prim(X)$. Extend $p$ to a free basis $(p,e_2,e_3,e_4)$ of $E$. Since $b(p)=1$ and $b(E)=X$, the images $b(e_2),b(e_3),b(e_4)$ generate $X\cong F_2$. Applying Nielsen reduction to $(e_2,e_3,e_4)$ under $b$ (leaving $p$ untouched) transforms $(e_2,e_3,e_4)$ into a free basis $(q,c_1,c_2)$ of $\langle e_2,e_3,e_4\rangle$ with $b(q)=1$ and $(b(c_1),b(c_2))$ a free basis of $X$. Thus $(p,q,c_1,c_2)$ and $(u,v,x,y)$ are two $b$-adapted free bases of $E$ with killed lists $(p,q)$ and $(u,v)$. Applying Lemma~\ref{lem:adapt} to $b\colon E\twoheadrightarrow X$ and $\varphi=a\colon E\to X$, we see that $(P_1,P_2)=(a(u),a(v))$ reaches $(a(p),a(q))$ by ordinary moves in $X^2$; in particular, $|\Delta(a(p),a(q))|=|\Delta(P)|=1$.

Because $w_1=a(p)\in\Prim(X)$, extend $w_1$ to a free basis $(w_1,c)$ of $X$. Writing the exponent vectors of $(w_1,a(q))$ in the basis $(w_1^{\mathrm{ab}},c^{\mathrm{ab}})$ of $X^{\mathrm{ab}}$ gives a matrix $\bigl(\begin{smallmatrix}1&0\\ k&\varepsilon\end{smallmatrix}\bigr)$ of determinant $\pm 1$, so $\varepsilon\in\{\pm 1\}$. Under the projection $X\twoheadrightarrow X/\nc{w_1}_X\cong\langle c\rangle\cong\Z$, the image of $a(q)$ is therefore $c^{\varepsilon}$, meaning $a(q)\equiv c^{\varepsilon}\pmod{\nc{w_1}_X}$. Holding row~$1$ equal to $w_1$, Lemma~\ref{lem:derived-moves}(2) carries $(w_1,a(q))$ to $(w_1,c^{\varepsilon})$ by ordinary moves, and inverting row~$2$ if $\varepsilon=-1$ produces the free basis $(w_1,c)$ of $X$ (compare~\cite[Corollary~2.1]{MyasnikovMyasnikovShpilrain2002}). By Nielsen's theorem~\cite{Nielsen1917}, $(w_1,c)$ reaches $(x,y)$ by inversions, right multiplications, and swaps~\eqref{eq:swap}, so $P\in\mathcal{A}$.
\end{proof}

\begin{corollary}\label{cor:section-intersection}
Let $P\in X^2$ satisfy $|\Delta(P)|=1$. If $J\le\ker b$ is a subgroup mapping isomorphically onto $X$ under $a$, and $J\cap H\ne\{1\}$ for some proper free factor $H<E$, then $P\in\mathcal{A}$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:ambient-primitive}(2), $J\cap H$ is a free factor of $J$. Since $J\cap H\ne\{1\}$, any member $z$ of a free basis of $J\cap H$ belongs to $\Prim(J)$. Because $a|_J\colon J\xrightarrow{\sim} X$ is an isomorphism, $a(z)\in\Prim(X)\cap a(H\cap\ker b)=D_H(P)\cap\Prim(X)$, so Theorem~\ref{thm:criterion} yields $P\in\mathcal{A}$.
\end{proof}

Every pair $P\in\mathcal{B}$ already admits a section $J\le\ker b$ of $a$ (obtained by lifting $x,y$ through $a|_{\ker b}\colon\ker b\twoheadrightarrow\nc{P_1,P_2}_X=X$), so existence of $J$ alone conveys only normal generation; the nontrivial requirement in Corollary~\ref{cor:section-intersection} is meeting a proper free factor away from $1$.

\section{Deciding a specified free factor and integer-weighted circuits}\label{sec:algorithm}

\subsection{Validating the factor and reducing to weighted Stallings graphs}\label{subsec:factor-reduction}

We first verify the input basis in Theorem~\ref{thm:specified-factor} and reduce the general rank-at-most-three homomorphism problem to Theorem~\ref{thm:weighted-circuits}.

Given $P=(P_1,P_2)\in X^2$ and a tuple $F=(f_1,\dots,f_s)$ of words in $E=F(x,y,u,v)$:
\begin{enumerate}
\item If $s>3$, reject immediately (no proper free factor of $F_4$ has rank exceeding $3$). If $s=0$, $F=()$ is the empty basis of the trivial proper free factor $H=\{1\}$, for which $D_{\{1\}}(P)=\{1\}$ and the reading answer is immediately negative.
\item For $1\le s\le 3$, fold the $s$-petal bouquet of $F$ over $\{x,y,u,v\}$~\cite[\S\S3--5]{KapovichMyasnikov2002} to obtain the finite connected based Stallings core $\Gamma_H$ of $H=\langle F\rangle$. Then $F$ is a free basis of $H$ if and only if $\rk(\pi_1(\Gamma_H))=|E_+(\Gamma_H)|-|V(\Gamma_H)|+1$ equals $s$. If $\rk(\pi_1(\Gamma_H))<s$, reject $F$.
\item Let $\Sigma_0\subseteq\{x,y,u,v\}$ be the set of ambient generators actually occurring as edge labels of $\Gamma_H$, and put $E_0=F(\Sigma_0)\le E$. Because $H\le E_0$ and $E_0$ is a free factor of $E$, Lemma~\ref{lem:ambient-primitive}(2) implies that $H$ is a free factor of $E$ if and only if $H$ is a free factor of $E_0$. If $|V(\Gamma_H)|=1$, $\Gamma_H$ is already a sub-rose of $R_{\Sigma_0}$, so $H$ is a free factor of $E_0$. If $|V(\Gamma_H)|\ge 2$, then $H\ne E_0$ (as $E_0$ has a single-vertex Stallings graph), so $H$ is a free factor of $E_0$ if and only if $s<|\Sigma_0|$ and, by Silva and Weil~\cite[Remark~3.3 and Corollary~3.4]{SilvaWeil2008}, $\Gamma_H$ can be reduced to a single-vertex folded graph by a sequence of vertex identifications (each followed by all forced Stallings folds) in which each step increases the graph rank $|E'|-|V'|+1$ by exactly $1$. Since $|V(\Gamma_H)|$ is finite and decreases at every vertex identification, this finite search decides whether $F$ is a free basis of a proper free factor $H<E$.
\end{enumerate}

Once $F$ is validated, testing $D_H(P)\cap\Prim(X)\ne\varnothing$ is the special case $L=H$, $\alpha=a|_H\colon H\to X$, and $\beta=b|_H\colon H\to X$ of the second assertion of Theorem~\ref{thm:specified-factor}. Now let $L$ be any free group with $\rk(L)\le 3$, $B$ a finite-rank free group, and $\alpha\colon L\to X$, $\beta\colon L\to B$ homomorphisms given on a basis of $L$. Compute $U=\alpha(L)\le X$ and $V=\beta(L)\le B$, together with $\alpha$-adapted and $\beta$-adapted bases of $L$, by folding and the effective adapted basis construction of Section~\ref{sec:lifting}. Set $d=\rk(L)-\rk(V)\in\{0,1,2,3\}$:
\begin{itemize}
\item \emph{Case $d=0$:} $\beta\colon L\twoheadrightarrow V$ is an isomorphism, $\ker\beta=\{1\}$, and $\alpha(\ker\beta)\cap\Prim(X)=\varnothing$ (output \emph{no}).
\item \emph{Case $d=1$:} Let $p\in\Prim(L)$ be the unique killed basis letter of a $\beta$-adapted basis of $L$, so $\ker\beta=\nc{p}_L$ and $\alpha(\ker\beta)=\nc{\alpha(p)}_U$. We claim that $\nc{\alpha(p)}_U\cap\Prim(X)\ne\varnothing$ if and only if $\alpha(p)\in\Prim(X)$. The reverse implication is immediate. Conversely, if $w\in\nc{\alpha(p)}_U\cap\Prim(X)$, then $w\in\Prim(U)$ by Lemma~\ref{lem:ambient-primitive}(1), and the Freiheitssatz proof of Lemma~\ref{lem:lift} inside $U$ shows $w=u\alpha(p)^{\varepsilon}u^{-1}$ for some $u\in U\le X$ and $\varepsilon\in\{\pm 1\}$; since $\Prim(X)$ is closed under inversion and conjugation in $X$, it follows that $\alpha(p)\in\Prim(X)$. Primitivity of the single word $\alpha(p)\in X$ is decided directly by cyclic reduction and Euclidean descent (Subsection~\ref{subsec:christoffel-mod}).
\item \emph{Case $d\ge 2$:} Because $\rk(L)\le 3$, we have $\rk(V)=\rk(L)-d\le 1$, so $V=\beta(L)$ is trivial or infinite cyclic. Fix an isomorphism of $V$ onto $\{0\}$ or $\Z$ to view $\beta$ as a height homomorphism $h\colon L\to\Z$ with $\ker\beta=\ker h$. Let $(l_1,\dots,l_s)$ be the killed list of an $\alpha$-adapted basis of $L$, so $\ker\alpha=\nc{l_1,\dots,l_s}_L$. Since $\Z$ is abelian, $h(\ker\alpha)=m\Z$ where $m=\gcd(h(l_1),\dots,h(l_s))\ge 0$ (taking $\gcd(\varnothing)=0$ and writing $\Z/0\Z=\Z$). Define the homomorphism
\begin{equation}\label{eq:lambda-char}
  \lambda\colon U\longrightarrow \Z/m\Z,\qquad \lambda(\alpha(z))=h(z)\pmod m\quad (z\in L).
\end{equation}
If $\alpha(z_1)=\alpha(z_2)$, then $z_1^{-1}z_2\in\ker\alpha$ has height in $m\Z$, so $\lambda$ is well-defined. Moreover, $\alpha(\ker\beta)=\ker\lambda$: clearly $\alpha(\ker h)\subseteq\ker\lambda$, and if $\lambda(\alpha(z))=0$, then $h(z)\in m\Z=h(\ker\alpha)$, so $h(z)=h(k)$ for some $k\in\ker\alpha$, giving $z k^{-1}\in\ker h$ with $\alpha(z k^{-1})=\alpha(z)$.
\end{itemize}

In Case $d\ge 2$, if $U=\{1\}$ then $U\cap\Prim(X)=\varnothing$ (output \emph{no}). Otherwise $1\le\rk(U)\le\rk(L)\le 3$. Let $(\Gamma,v_0)$ be the finite connected based folded Stallings graph of $U\le X$ over $\{x,y\}$. Choose a spanning tree $T$ of $\Gamma$; assign weight $0\in\Z$ to every oriented edge in $T$, and to each positive chord $e\notin T$ assign an integer representative $w(e)\in\Z$ of $\lambda([\gamma_{o(e)}e\bar{\gamma}_{t(e)}])$ (with $w(\bar{e})=-w(e)$), where $\gamma_v$ denotes the unique $T$-path from $v_0$ to $v$. Because the fundamental loops of chords form a free basis of $U=\pi_1(\Gamma,v_0)$, summing $w$ along any closed walk at $v_0$ representing $g\in U$ yields $\lambda(g)$ in $\Z$ (when $m=0$) or modulo $m$ (when $m>0$). Notice also that for a rank-three factor $H<E$ in Theorem~\ref{thm:criterion}, $E=H*\langle t\rangle$ implies $X=b(E)=\langle b(H),b(t)\rangle$, so $\rk(b(H))\in\{1,2,3\}$, with $\rk(b(H))=3$ falling immediately under Case $d=0$.

\begin{lemma}\label{lem:circuit-reduction}
Let $(\Gamma,v_0)$ be a finite connected based folded graph over $\{x,y\}$ for $U=\pi_1(\Gamma,v_0)\le X$ equipped with edge weights realizing $\lambda\colon U\to\Z/m\Z$ ($m\ge 0$), and let $t\in\Z$. There exists $g\in U\cap\Prim(X)$ with $\lambda(g)\equiv t\pmod m$ if and only if $\Gamma$ contains a closed walk (at some vertex $v_1\in V(\Gamma)$) whose label is a cyclically reduced primitive word of $X$ and whose total weight equals $t$ (for $m=0$) or is congruent to $t$ modulo $m$ (for $m>0$).
\end{lemma}
\begin{proof}
Suppose $g\in U\cap\Prim(X)$ satisfies $\lambda(g)\equiv t\pmod m$. Write the freely reduced word representing $g$ as $u c u^{-1}$, where $c$ is nonempty and cyclically reduced; then $c\in\Prim(X)$. Because $\Gamma$ is folded, $u c u^{-1}$ labels a unique reduced closed walk at $v_0$: let $v_1$ be the vertex reached after the prefix $u$ and $v_2$ the vertex reached after $u c$. The suffix $u^{-1}$ walks from $v_2$ to $v_0$, meaning its reverse $u$ walks from $v_0$ to $v_2$. By determinism of the folded graph $\Gamma$, the unique $u$-walk from $v_0$ ends at $v_1=v_2$. Thus $c$ labels a closed walk at $v_1$, and since $w(u^{-1})=-w(u)$, its weight $w(c)=w(u)+w(c)+w(u^{-1})=w(u c u^{-1})$ represents $\lambda(g)$.

Conversely, suppose a cyclically reduced word $c\in\Prim(X)$ labels a closed walk at $v_1\in V(\Gamma)$ of weight $w(c)\equiv t\pmod m$. Choose any walk $\gamma$ in the connected graph $\Gamma$ from $v_0$ to $v_1$, with word label $u\in X$. Then $\gamma c\bar{\gamma}$ is a closed walk at $v_0$ representing $g=u c u^{-1}\in U$. Because $c\in\Prim(X)$, its conjugate $g$ lies in $\Prim(X)$, and free cancellations in $u c u^{-1}$ cancel opposite edge weights $w(e)+w(\bar{e})=0$, giving $\lambda(g)\equiv w(\gamma)+w(c)-w(\gamma)=w(c)\equiv t\pmod m$.
\end{proof}

By Lemma~\ref{lem:circuit-reduction} with $t=0$, Theorem~\ref{thm:weighted-circuits} implies Theorem~\ref{thm:specified-factor}.

\subsection{Rank-two primitive words and finite moduli}\label{subsec:christoffel-mod}

Every cyclically reduced word $c\in\Prim(X)$ uses at most one orientation of $x$ and at most one orientation of $y$ (compare~\cite{OsborneZieschang1981,CohenMetzlerZimmermann1981} and the argument below). Fix a signed pair $(X_0,Y_0)\in\{x,x^{-1}\}\times\{y,y^{-1}\}$, and consider the positive monoid $\{X_0,Y_0\}^+$. All positive primitive conjugacy classes over $(X_0,Y_0)$ are generated up to cyclic permutation from the single letters $X_0$ and $Y_0$ by iterating the two positive Sturmian automorphisms
\begin{equation}\label{eq:sturmian-subs}
  \sigma_1\colon (X_0,Y_0)\longmapsto (X_0 Y_0,\,Y_0),\qquad \sigma_2\colon (X_0,Y_0)\longmapsto (X_0,\,Y_0 X_0)
\end{equation}
\cite[Theorem~3.2 and Corollary~3.3]{KasselReutenauer2007}, \cite[Proposition~3.2]{SilvaWeil2010}. Indeed, every word produced from $(X_0,Y_0)$ by~\eqref{eq:sturmian-subs} belongs to a positive free basis of $X$ and is therefore cyclically reduced and primitive. Conversely, given any cyclically reduced primitive $c$, choose the signs of $X_0,Y_0$ to obtain an exponent vector $(p,q)=(\exp_{X_0}c,\exp_{Y_0}c)\in\Z_{\ge 0}^2\setminus\{(0,0)\}$. A primitive vector satisfies $\gcd(p,q)=1$. Applying~\eqref{eq:sturmian-subs} in reverse order of the subtractive Euclidean steps for $(p,q)$ produces a positive primitive word $c_0$ with the same exponent vector $(p,q)$. Extending $c$ and $c_0$ to bases $(c,z)$ and $(c_0,z_0)$ of $F(X_0,Y_0)$ of determinant $+1$ in $\GL_2(\Z)$, the two exponent matrices share first column $(p,q)^{\mathsf{T}}$ and hence agree in $\SL_2(\Z)$ after replacing $z_0$ by $z_0 c_0^k$ for a unique $k\in\Z$. Because $\ker(\Aut(F_2)\to\GL_2(\Z))=\Inn(F_2)$~\cite{Nielsen1917}, \cite[\S 5.2, Theorems~5.2--5.3]{BerstelEtAl2009}, $c$ and $c_0$ are conjugate in $X$, hence cyclic permutations of one another. Indeed conjugating by one letter either rotates a cyclically reduced word or adds a pair of outside inverse letters. In the latter case the remaining letters of a reduced conjugator extend that outside pair and cyclic reduction removes the entire added part. This proves the sign assertion as well. This also yields a direct primitivity test for a single word $w\in X$: cyclically reduce $w$, verify that it uses at most one sign of each generator with $\gcd(p,q)=1$, construct $c_0$ by Euclidean batches, and test whether $c_0$ is a substring of $w_{\mathrm{cyc}}^2$.

Crucially, on any weighted graph $\Gamma$, a closed walk starting at $v_1$ labeled by a cyclic rotation $u_2 u_1$ of $c_0=u_1 u_2$ is simply the closed walk of the same total weight labeled by $c_0$ starting at the intermediate vertex reached after $u_2$. Hence testing whether $\Gamma$ admits a primitive-labeled closed walk of weight $t$ (or $t\bmod m$) reduces to testing, across the four sign choices $(X_0,Y_0)\in\{x,x^{-1}\}\times\{y,y^{-1}\}$, whether some word generated directly by~\eqref{eq:sturmian-subs} labels a closed walk of that weight at some vertex of $\Gamma$.

\begin{proof}[Proof of Theorem~\ref{thm:weighted-circuits}\textup{(2)}]
Fix $m\ge 1$ and let $V(\Gamma)=\{0,\dots,n-1\}$. Any word $W\in\{X_0,Y_0\}^+$ induces a partial function $f_W\colon V(\Gamma)\rightharpoonup V(\Gamma)\times (\Z/m\Z)$ sending each vertex $i$ from which the unique $W$-walk in $\Gamma$ is defined to its endpoint and accumulated weight modulo $m$. Concatenation $W_1 W_2$ composes these weighted partial functions via $(f_{W_2}\circ f_{W_1})(i)=(j,(a+b)\bmod m)$ whenever $f_{W_1}(i)=(k,a)$ and $f_{W_2}(k)=(j,b)$. Because the set of pairs $(f_U,f_V)$ of partial functions $V(\Gamma)\rightharpoonup V(\Gamma)\times(\Z/m\Z)$ has finite cardinality at most $(nm+1)^{2n}$, breadth-first or depth-first closure from $(f_{X_0},f_{Y_0})$ under $(f_U,f_V)\mapsto (f_V\circ f_U,f_V)$ and $(f_U,f_U\circ f_V)$ terminates for each of the four sign choices. Accept if and only if some reachable $(f_U,f_V)$ satisfies $f_U(i)=(i,t\bmod m)$ or $f_V(i)=(i,t\bmod m)$ for some $i\in V(\Gamma)$. No bound on $\rk(\pi_1(\Gamma))$ is used.
\end{proof}

\subsection{Exact integer weights on incomplete graphs}\label{subsec:incomplete-graphs}

Assume $m=0$ and $\rk(\pi_1(\Gamma))=r\le 3$. For $r=0$ a tree has no nonempty reduced closed walk, so return no. Choose a basepoint and write $U$ for the subgroup read there. Complete the connected folded graph to a covering of the rose by adding an edge to a fresh vertex at every missing signed direction, continuing outwards. The added trees leave $\pi_1$ unchanged, so $\Gamma$ embeds in the right coset graph for $U$. If any direction is missing the resulting cover is infinite. Otherwise $\Gamma$ itself is a finite cover. This gives the criterion even with hanging trees (compare~\cite[Proposition~8.3]{KapovichMyasnikov2002} for cores). Here we assume $\Gamma$ is incomplete, so $\lbrack X:U\rbrack=\infty$.

Fix a sign choice $(X_0,Y_0)\in\{x,x^{-1}\}\times\{y,y^{-1}\}$. Every nonempty closed walk $\gamma$ in $\Gamma$ labeled by a word in $\{X_0,Y_0\}^+$ traverses an \emph{exact support} $S=(A,B)$ consisting of the subsets $A$ and $B$ of directed $X_0$-edges and $Y_0$-edges of $\Gamma$ used at least once by $\gamma$; the directed graph on incident vertices $V(A,B)$ is nonempty and strongly connected. If $A=\varnothing$ or $B=\varnothing$, primitivity forces $\gamma$ to be a single length-one loop of weight $t$, checked directly across the finitely many loops of $\Gamma$. With both letters present try both orders for the first contraction, interchanging the named letters and edge sets as needed.

When both $A\ne\varnothing$ and $B\ne\varnothing$, any positive primitive word $c$ produced by~\eqref{eq:sturmian-subs} that uses both letters is obtained from a single letter by grouping consecutive identical substitutions (after discarding any leading substitutions fixing the initial single letter) into maximal alternating runs of lengths $h_1,\dots,h_s\ge 1$. Working \emph{backwards} from $c$:
\begin{itemize}
\item In a run contracting a current ordered pair of partial maps $(A,B)$ with exponent $h\ge 1$ (contracting every block $A B^h\mapsto A'$ while retaining a subset $B'\subseteq B$ of uncontracted $B$-occurrences, with roles of the two letters interchangeable at the start), every $A$-edge in the exact support is followed by $h$ defined steps of $B$, so $A'=B^h\circ A$ must be defined on the entire domain $\dom(A)$, summing edge weights along each $(h+1)$-edge walk.
\item Every edge of $B$ in the exact support of the current word is traversed either within one of the $A B^h$ blocks or as a retained letter in $B'$; writing $\mathrm{used}_h(A,B)=\bigcup_{k=0}^{h-1} B^k(\im(A))\subseteq\dom(B)$ for the $B$-starts traversed by $A B^h$, exact support preservation requires $\mathrm{used}_h(A,B)\cup\dom(B')=\dom(B)$.
\item If $B'=\varnothing$, a primitive continuation must consist of just one letter. Require $|\dom(A')|=|\dom(A)|=1$, $\mathrm{used}_h(A,B)=\dom(B)$, and the sole edge of $A'$ to be a loop $v\to v$. Then choose that loop once and emit its weight. Reject otherwise.
\item If $B'\ne\varnothing$, the contracted word uses both $A'$ and $B'$ and comes from a preceding run of the opposite type $B'(A')^\ell$ ($\ell\ge 1$). In any word in the image of $A'\mapsto A'$, $B'\mapsto B'(A')^\ell$ ($\ell\ge 1$) containing at least one $A'$, every $B'$ is immediately followed by $A'$ and therefore cannot be preceded cyclically by another $B'$; thus every $B'$ is flanked on both sides by $A'$. Consequently, $B'$ must satisfy the flanking inclusions
\begin{equation}\label{eq:flanking}
  \dom(B')\subseteq \im(A'),\qquad \im(B')\subseteq \dom(A'),
\end{equation}
and the directed graph $(V(B',A'),B'\cup A')$ must be strongly connected, after which roles switch to $(B',A')$.
\end{itemize}
Conversely, start with a terminal loop taken once. Expand in reverse order. At each step send the contracted first letter to the former first letter followed by $h$ copies of the former second letter, fixing the second letter. This is a basis change on the formal letters even if $B'$ is empty. Each contracted edge expands along its defining path. Thus every $A$-edge occurs and the traversed $B$-edges have domains $\mathrm{used}_h\cup\dom(B')=\dom(B)$. Induction reconstructs a closed walk in $\Gamma$ with primitive label, exact initial support and emitted weight.

\begin{lemma}\label{lem:support-properties}
Let $\Gamma$ be incomplete of rank $r$, so $\lbrack X:U\rbrack=\infty$. At every stage $(A,B)$ reachable from a strongly connected initial support by backward run contractions:
\begin{enumerate}
\item $A$ and $B$ are partial injections on $V=V(A,B)$;
\item $|A|+|B|-|V|+1\le r$; and
\item $\min(|A|,|B|)<|V|$ (that is, $A$ and $B$ cannot both be permutations of $V$).
\end{enumerate}
\end{lemma}
\begin{proof}
Embed $V(\Gamma)$ into the infinite right-coset space $U\backslash X$ via the full Schreier coset graph $\widehat{\Gamma}$ of $U$. At any stage, the current positive symbols $(\widetilde{X},\widetilde{Y})$ form a free basis of $X$ (since $(X_0,Y_0)\mapsto (X_0 Y_0^h,Y_0)$ and $(X_0,Y_0)\mapsto (X_0,Y_0 X_0^\ell)$ lie in $\Aut(X)$), and every edge $u\to v$ in $A$ (respectively $B$) sends the coset $u$ to $u\cdot\widetilde{X}$ (respectively $u\cdot\widetilde{Y}$). Right multiplication by a group element on $U\backslash X$ is bijective, proving~(1). Moreover, $(V,A\cup B)$ is a finite connected subgraph of the Schreier coset graph $\widehat{\Gamma}_{(\widetilde{X},\widetilde{Y})}$ of $U$ with respect to the free basis $(\widetilde{X},\widetilde{Y})$ (distinct symbols $\widetilde{X}\ne\widetilde{Y}^{\pm 1}$ label distinct edge orbits). Extending a spanning tree of $(V,A\cup B)$ to a spanning tree of $\widehat{\Gamma}_{(\widetilde{X},\widetilde{Y})}$ shows that the $|A|+|B|-|V|+1$ chords of $(V,A\cup B)$ embed into a Schreier basis of $U\cong F_r$, giving~(2). Finally, if both $A$ and $B$ were permutations of the finite nonempty set $V\subseteq U\backslash X$, then $V$ would be invariant under $\widetilde{X}^{\pm 1}$ and $\widetilde{Y}^{\pm 1}$, hence invariant under the transitive right action of $X=\langle\widetilde{X},\widetilde{Y}\rangle$ on the infinite set $U\backslash X$, a contradiction. This proves~(3).
\end{proof}

\begin{lemma}\label{lem:switch-drop}
At every non-terminal switch from $(A,B)$ to $(B',A')$ ($A'=B^h\circ A$, $\varnothing\ne B'\subseteq B$), the edge counts $p=|A|$, $q=|B|$, and $q'=|B'|$ satisfy $p\le q$, $|A'|=p$, and $q'\le p$, with strict inequality $q'<q$. Consequently, $|B'|+|A'|<|A|+|B|$, and every branch undergoes only finitely many switches.
\end{lemma}
\begin{proof}
Because $A'=B^h\circ A$ ($h\ge 1$) is defined on all of $\dom(A)$, we have $\im(A)\subseteq\dom(B)$; since $A$ and $B$ are partial injections (Lemma~\ref{lem:support-properties}(1)), $p=|\dom(A)|=|\im(A)|\le|\dom(B)|=q$ and $|A'|=|\dom(A)|=p$. By~\eqref{eq:flanking} and partial injectivity of $B'$ and $A'$, $q'=|\dom(B')|\le|\im(A')|=p\le q$. Suppose for contradiction that $q'=q$. Then $p=q=q'$ and $B'=B$. From $\dom(B)=\dom(B')\subseteq\im(A')\subseteq\im(B)$ and $|\dom(B)|=|\im(B)|<\infty$, it follows that $\dom(B)=\im(B)$, so $B$ is a permutation of $\dom(B)$, and also $\im(A')=\dom(B)$. Since $|\im(A)|=p=q=|\dom(B)|$ and $\im(A)\subseteq\dom(B)$, we have $\im(A)=\dom(B)$, while~\eqref{eq:flanking} gives $\im(B)=\im(B')\subseteq\dom(A')=\dom(A)$, forcing $\dom(A)=\dom(B)=\im(A)=\im(B)=V(A,B)$. Then both $A$ and $B$ permute $V(A,B)$, contradicting Lemma~\ref{lem:support-properties}(3). Thus $q'<q$, and $|B'|+|A'|=q'+p<q+p$.
\end{proof}
\newpage
\begin{lemma}\label{lem:long-runs}
Let $(A,B)$ be a strongly connected stage with $A\ne\varnothing$, $B\ne\varnothing$, and $v=|V(A,B)|$, and suppose $B^h\circ A$ is defined on all of $\dom(A)$ for some $h\ge v$. Then:
\begin{enumerate}
\item $B$ is a permutation of all $v$ vertices of $V(A,B)$, $\mathrm{used}_h(A,B)=\dom(B)$, and $p=|A|$ satisfies $1\le p\le r-1$;
\item along any branch of switches, at most $r-1$ runs satisfy $h\ge |V|$ (at most two such runs when $r\le 3$).
\end{enumerate}
\end{lemma}
\begin{proof}
Take any vertex $w\in V(A,B)$. Since $(V(A,B),A\cup B)$ is strongly connected and $A\ne\varnothing$, choose a directed walk starting with an $A$-edge and ending at $w$, and let $u\xrightarrow{A}v_1$ be the last $A$-edge along this walk; then $w=B^k(v_1)$ for some $k\ge 0$ and $v_1\in\im(A)$. Because $h\ge v$ and $B^h(v_1)$ is defined, the $v+1$ vertices $v_1,B(v_1),\dots,B^v(v_1)$ in $V(A,B)$ repeat: $B^a(v_1)=B^b(v_1)$ for some $0\le a<b\le v$. Applying partial injectivity of $B$ $a$ times yields $v_1=B^{b-a}(v_1)$, so $v_1$ lies on a directed $B$-cycle of length $b-a\le v\le h$. Therefore every vertex $w=B^k(v_1)$ of $V(A,B)$ lies on the $B$-cycle of some $v_1\in\im(A)$ and is visited within the first $v\le h$ steps of $B$ from $v_1$. Hence $B$ is a bijection $V(A,B)\to V(A,B)$ ($|B|=v$) and $\mathrm{used}_h(A,B)=\dom(B)$. By Lemma~\ref{lem:support-properties}(3) and~(2), $p=|A|<v$ and $p+1=p+v-v+1\le r$, so $1\le p\le r-1$, proving~(1).

For~(2), immediately after such a long run the switched pair $(B',A')$ satisfies $|A'|=p$ and $|B'|\le p$ by Lemma~\ref{lem:switch-drop}, and at every subsequent switch $(\widetilde{A},\widetilde{B})\mapsto (\widetilde{B}',\widetilde{A}')$ Lemma~\ref{lem:switch-drop} maintains $\max(|\widetilde{B}'|,|\widetilde{A}'|)\le\max(|\widetilde{A}|,|\widetilde{B}|)\le p$. If a later stage $(\widetilde{A},\widetilde{B})$ executes another long run ($\tilde{h}\ge |V(\widetilde{A},\widetilde{B})|$), part~(1) gives $\tilde{p}=|\widetilde{A}|<|\widetilde{B}|\le p$, so $\tilde{p}\le p-1$. Because $p_1\in\{1,\dots,r-1\}$ at the first long run and $p_1>p_2>\dots\ge 1$ along subsequent long runs, there are at most $r-1$ long runs on any branch.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted-circuits}\textup{(1)} on incomplete graphs]
Assume $\Gamma$ is incomplete of positive rank $r\le 3$. For each of the four sign choices $(X_0,Y_0)$, enumerate all nonempty strongly connected supports $(A_0,B_0)$ (testing single loops when one letter set is empty) and, for two nonempty sets, start with both orders and explore the finite tree of backward switches bounded by Lemma~\ref{lem:switch-drop}. At a stage $(A,B)$ with $v=|V(A,B)|$ (skipping branches with $|A|>|B|$ by Lemma~\ref{lem:switch-drop}):
\begin{itemize}
\item Test each short exponent $1\le h<v$ for which $B^h\circ A$ is defined on $\dom(A)$ individually.
\item For long exponents $h\ge v$, Lemma~\ref{lem:long-runs}(1) shows that $h\ge v$ can occur only when $|B|=v$ ($B$ permutes $V(A,B)$). Let $d=\ord(B)\ge 1$ be the least common multiple of the cycle lengths of $B$. Branch over the $d$ base exponents $v\le h_0<v+d$ and introduce a fresh parameter $i\in\Z_{\ge 0}$ representing $h=h_0+d i$. Because $B^d=\mathrm{id}_V$ and $h_0\ge v$ already traverses every $B$-cycle ($\mathrm{used}_{h_0}(A,B)=\dom(B)$), the endpoint $B^{h_0+di}(A(s))=B^{h_0}(A(s))$ and traversed edge set are independent of $i\in\Z_{\ge 0}$, while the edge weight of $s\to B^h(A(s))$ equals the weight at $h_0$ plus $i$ times the $d$-step period weight $\sum_{k=0}^{d-1} w_B(B^{h_0+k}(A(s)))$.
\end{itemize}
By Lemma~\ref{lem:long-runs}(2), at most $r-1\le 2$ parameters $i,j\in\Z_{\ge 0}$ arise on any branch, and because $i$ enters affine-linearly at the first long run and subsequent path compositions add weights without multiplying $i$ by itself (and $j$ sums weights affine-linear in $i$ along cycles of the second long run), every terminal loop emits a multiaffine weight polynomial $A_2 ij + B_1 i + C_1 j + D_0$ in at most two nonnegative integer variables (treating unused variables as having zero coefficients), where every assignment $(i,j)\in\Z_{\ge 0}^2$ expands to a valid primitive closed walk.

Setting $D=D_0-t$, it remains to decide whether
\begin{equation}\label{eq:bilinear}
  A_2 ij + B_1 i + C_1 j + D = 0
\end{equation}
admits a solution $(i,j)\in\Z_{\ge 0}^2$:
\begin{enumerate}
\item If $A_2\ne 0$, multiply~\eqref{eq:bilinear} by $A_2$ to rewrite it as $(A_2 i + C_1)(A_2 j + B_1) = B_1 C_1 - A_2 D =: K$. When $K\ne 0$, test the finitely many signed divisors $r\mid K$ for $A_2\mid (r-C_1)$, $A_2\mid (K/r - B_1)$, $(r-C_1)/A_2\ge 0$, and $(K/r - B_1)/A_2\ge 0$. When $K=0$, a solution in $\Z_{\ge 0}^2$ exists if and only if either $A_2\mid (-C_1)$ with $-C_1/A_2\ge 0$ (taking $j=0$) or $A_2\mid (-B_1)$ with $-B_1/A_2\ge 0$ (taking $i=0$).
\item If $A_2=0$,~\eqref{eq:bilinear} is linear: $B_1 i + C_1 j = -D$. If $B_1=C_1=0$, test $D=0$. If exactly one of $B_1,C_1$ is nonzero (say $B_1\ne 0, C_1=0$), test $B_1\mid (-D)$ and $-D/B_1\ge 0$. If $B_1\ne 0$ and $C_1\ne 0$, set $g=\gcd(|B_1|,|C_1|)$; require $g\mid D$, put $(b',c',d')=(B_1/g,C_1/g,D/g)$, compute $u,v\in\Z$ with $b' u + c' v = 1$, and let $i_0=(-d' u)\bmod |c'|\in\{0,\dots,|c'|-1\}$ be the least nonnegative $i$-coordinate of an integer solution, with $j_0=(-d'-b' i_0)/c'$. All integer solutions with $i\ge 0$ are $(i_0+n|c'|,\,j_0+n\delta)$ for $n\in\Z_{\ge 0}$, where $\delta=-b'|c'|/c'$; hence a solution in $\Z_{\ge 0}^2$ exists if and only if $j_0\ge 0$ or $\delta>0$.
\end{enumerate}
Because the search tree and divisor tests are finite, this decides Theorem~\ref{thm:weighted-circuits}(1) on all incomplete graphs of rank at most three.
\end{proof}

\begin{example}\label{ex:mixed-bilinear}
To see that nonzero mixed terms $A_2 ij$ genuinely occur at rank three, take $V=\{0,1,2\}$ (incomplete, since $X_0$ is undefined at $2$), let $X_0$ swap $0\leftrightarrow 1$ with weights $0,0$, and let $Y_0$ cycle $0\to 1\to 2\to 0$ with weights $-10,11,0$ respectively ($|X_0|+|Y_0|-|V|+1=2+3-3+1=3$). The cycle sum of $Y_0$ is $+1$. For $i,j\in\Z_{\ge 0}$, the positive primitive words $Y_0(X_0 Y_0^{3+3i})^{3+2j}$ start and close at vertex $0$ with exact weight $-10 + (3+2j)(1+i) = 2ij + 3i + 2j - 7$, hitting weight $0$ at $(i,j)=(1,1)$ via $Y_0(X_0 Y_0^6)^5$.
\end{example}

\subsection{Exact integer weights on complete graphs of rank at most three}\label{subsec:complete-covers}

When $\Gamma$ is complete ($|E_+(\Gamma)|=2|V(\Gamma)|$) and connected of rank $r\le 3$, $\Gamma$ is a $d$-sheeted covering of the two-petal rose $R_{\{x,y\}}$ with $r=2d-d+1=d+1$, so $d\in\{1,2\}$.

At degree $d=1$ ($r=2$, $|V(\Gamma)|=1$), let $a=w(x)$ and $b=w(y)$ be the two loop weights. The exponent vectors of primitive words in $X$ are precisely the coprime pairs $(p,q)\in\Z^2$ with $\gcd(p,q)=1$. If $a=b=0$, only $t=0$ is achieved. If $(a,b)\ne(0,0)$ with $g=\gcd(|a|,|b|)>0$, choose $M\in\SL_2(\Z)$ satisfying $(a,b)M=(g,0)$; under $(p,q)^{\mathsf{T}}=M(p',q')^{\mathsf{T}}$ ($\gcd(p,q)=\gcd(p',q')$), the equation $ap+bq=t$ becomes $g p'=t$, which has the coprime solution $(p',q')=(t/g,1)$ whenever $g\mid t$. Thus weight $t$ is achieved if and only if $g\mid t$.

At degree $d=2$ ($r=3$, $V(\Gamma)=\{0,1\}$), connectivity forces at least one generator to exchange the sheets. Permute $x,y$ so that $x$ does. If both do, change basis to $(x',y')=(x,x^{-1}y)$. Give each new edge the transition and weight of its expanded path in the old graph. In particular $y'$ fixes each sheet. Conversely substitution $y=x'y'$ restores the old transition and weight, since the added backtrack cancels. Both substitutions preserve primitivity. After expansion freely and cyclically reduce a closed walk, allowing a change of starting vertex. Each deleted inverse pair has weight zero, so the attainable primitive circuit weights agree in both directions. Rename the new basis $x,y$ and set
\[
  a = w(0\xrightarrow{x}1) + w(1\xrightarrow{x}0),\qquad b = w(0\xrightarrow{y}0),\qquad c = w(1\xrightarrow{y}1).
\]

\begin{lemma}\label{lem:double-cover-weight}
In the sheet-adapted basis $(x,y)$ on a connected two-sheeted cover $\Gamma$, a cyclically reduced primitive word $w_0\in\Prim(X)$ labels a closed walk on $\Gamma$ if and only if its exponent vector has the form $(2k,q)\in\Z^2$ with $q$ odd and $\gcd(k,q)=1$. For every such $(k,q)$, the doubled weights $2W_0,2W_1$ of the closed walks labeled by $w_0$ starting at the two sheets $\{0,1\}$ form the two-element (or singleton when $b=c$) set
\begin{equation}\label{eq:double-weight}
  \{2W_0,\,2W_1\} = \bigl\{\,2ak + (b+c)q + (b-c),\;\; 2ak + (b+c)q - (b-c)\,\bigr\}.
\end{equation}
\end{lemma}
\begin{proof}
Because $x^{\pm 1}$ flips sheet parity modulo $2$ while $y^{\pm 1}$ preserves it, a word of exponent vector $(P,q)$ closes on $\{0,1\}$ if and only if $P=2k$ is even; primitivity forces $\gcd(2k,q)=1$, which is equivalent to $q$ odd and $\gcd(k,q)=1$. Cyclic rotation of $w_0$ permutes the starting sheet without altering the multiset $\{W_0,W_1\}$, so we may evaluate the standard mechanical Christoffel representative of $(2k,q)$.

If $k=0$, then $q=\varepsilon_y\in\{\pm 1\}$ and $w_0=y^{\varepsilon_y}$ has weights $W_0=\varepsilon_y b$ and $W_1=\varepsilon_y c$, giving $\{2W_0,2W_1\}=\{(b+c)q\pm(b-c)\}$, which matches~\eqref{eq:double-weight}.

If $k\ne 0$, put $p=2|k|\ge 2$, $s=|q|\ge 1$ (odd), $X_0=x^{\operatorname{sgn}(k)}$, and $Y_0=y^{\operatorname{sgn}(q)}$ ($\varepsilon_y=\operatorname{sgn}(q)\in\{\pm 1\}$). Use the lower Christoffel representative~\cite[\S3]{KasselReutenauer2007}, namely $\prod_{i=0}^{p-1} X_0 Y_0^{m_i}$, where $m_i=\lfloor(i+1)s/p\rfloor-\lfloor is/p\rfloor$ for $0\le i<p$. Starting at sheet $\sigma\in\{0,1\}$, the $p=2|k|$ steps of $X_0$ alternate between $0\to 1$ and $1\to 0$ equally ($|k|$ times each), contributing $|k|\cdot\operatorname{sgn}(k)a = ak$ for either sign of $k$. After the $i$-th $X_0$-step, the walk sits at sheet $(\sigma+i+1)\bmod 2$, so for $\sigma=0$ even indices $i$ traverse $Y_0^{m_i}$ on sheet~$1$ and odd indices $i$ traverse $Y_0^{m_i}$ on sheet~$0$ (reversed for $\sigma=1$). Write $s=hp+l$ with $h=\lfloor s/p\rfloor\ge 0$ and $1\le l<p$; since $s$ is odd and $p$ is even, $l$ is odd. Putting $r_i=(is)\bmod p\in\{0,\dots,p-1\}$, we have $m_i=h+1$ if $r_i\in\{p-l,\dots,p-1\}$ and $m_i=h$ otherwise. Because $\gcd(s,p)=1$, $i\mapsto r_i$ is a bijection on $\{0,\dots,p-1\}$, and because $s$ is odd and $p$ is even, $r_i\equiv is\equiv i\pmod 2$. The consecutive interval $\{p-l,\dots,p-1\}$ of odd length $l$ begins at $p-l$ (odd) and ends at $p-1$ (odd), so it contains $(l+1)/2$ odd residues and $(l-1)/2$ even residues. Summing over the $|k|$ odd and $|k|$ even indices in $\{0,\dots,p-1\}$ gives $S_{\mathrm{odd}}-S_{\mathrm{even}}=1$ and $S_{\mathrm{odd}}+S_{\mathrm{even}}=s=|q|$, whence $2S_{\mathrm{odd}}=|q|+1$ and $2S_{\mathrm{even}}=|q|-1$. Multiplying by $\varepsilon_y b$ and $\varepsilon_y c$ (noting $\varepsilon_y|q|=q$) yields $2W_0=2ak+\varepsilon_y b(|q|+1)+\varepsilon_y c(|q|-1)=2ak+(b+c)q+\varepsilon_y(b-c)$ and $2W_1=2ak+(b+c)q-\varepsilon_y(b-c)$, proving~\eqref{eq:double-weight}.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:weighted-circuits} and~\ref{thm:specified-factor}]
For a connected two-sheeted cover ($d=2,r=3$), set $A=2a$ and $B=b+c$. By Lemma~\ref{lem:double-cover-weight}, a primitive closed walk of weight $t$ exists if and only if for at least one sign $\varepsilon\in\{-1,+1\}$, setting $T=2t-\varepsilon(b-c)$, the linear equation $Ak+Bq=T$ admits an integer solution $(k,q)\in\Z^2$ with $q$ odd and $\gcd(k,q)=1$:
\begin{itemize}
\item If $A=B=0$, such a solution exists (e.g.\ $(k,q)=(0,1)$) if and only if $T=0$.
\item If $(A,B)\ne(0,0)$, put $g=\gcd(|A|,|B|)>0$; require $g\mid T$, and set $(A',B',T')=(A/g,B/g,T/g)$ with $\gcd(A',B')=1$. When $T'=0$, the coprime solutions of $A'k+B'q=0$ are $\pm(B',-A')$, which have $q$ odd if and only if $A'$ is odd.
\item When $(A,B)\ne(0,0)$, $g\mid T$, and $T'\ne 0$, compute $u,v\in\Z$ with $A'u+B'v=1$, giving particular solution $(k_0,q_0)=(uT',vT')$ and general integer solution $(k(n),q(n))=(k_0+B'n,\,q_0-A'n)$ ($n\in\Z$). Clearly $q(n)$ can be made odd if and only if either $q_0$ is odd or $A'$ is odd. We claim this necessary parity condition is also sufficient to achieve $\gcd(k(n),q(n))=1$ simultaneously. Indeed, any prime $p\mid\gcd(k(n),q(n))$ divides $A'k(n)+B'q(n)=T'\ne 0$. Imposing $q(n)\equiv 1\pmod 2$ (which leaves $n\bmod 2$ unrestricted if $A'$ is even and $q_0$ is odd, or fixes $n\equiv q_0-1\pmod 2$ if $A'$ is odd) already ensures $2\nmid q(n)$, excluding $p=2$. For each of the finitely many odd primes $p\mid T'$, since $\gcd(A',B')=1$, either $p\nmid A'$ (so $q(n)\equiv 0\pmod p$ forbids a single residue class of $n\bmod p$, leaving $p-1\ge 2$ valid classes with $p\nmid q(n)$) or $p\mid A'$ and $p\nmid B'$ (so $k(n)\equiv 0\pmod p$ forbids a single residue class of $n\bmod p$, leaving $p-1\ge 2$ valid classes with $p\nmid k(n)$). By the Chinese Remainder Theorem across $2$ and the odd prime divisors of $T'$, there exists $n\in\Z$ with $q(n)$ odd and no prime dividing $\gcd(k(n),q(n))$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:weighted-circuits}, and hence of Theorem~\ref{thm:specified-factor}.
\end{proof}

\section{Worked obstruction on $\mathrm{AK}(2)$ and the linear Stallings-size lower bound}\label{sec:size-bounds}

\subsection{Failure of the standard factors on $\mathrm{AK}(2)$}\label{subsec:ak2-example}

Write $\mathrm{AK}(2)=(P_1,P_2)=(x^2 y^{-3},\,x y x y^{-1} x^{-1} y^{-1})\in X^2$ for the $n=2$ Akbulut--Kirby pair, which satisfies $\Delta(\mathrm{AK}(2))=2(-1)-(-3)(1)=1$ and belongs to $\mathcal{A}$ by Proposition~\ref{prop:ak2} below and Theorem~\ref{thm:criterion}. Consider the two natural rank-three coordinate factors $H_x=\langle u,v,x\rangle$ and $H_y=\langle u,v,y\rangle$ of $E=F(x,y,u,v)$.

\begin{table}[htbp]
\centering
\caption{Weighted based folded Stallings graphs $\Gamma_g$ ($g\in\{x,y\}$, base vertex $0$) for $U_g=\langle P_1,P_2,g\rangle\le X$ on $\mathrm{AK}(2)=(x^2 y^{-3},\,xyxy^{-1}x^{-1}y^{-1})$ with erasing height $h(u,v,g)=(0,0,1)$.}\label{tab:ak2-graphs}
\begin{tabular}{@{}clll@{}}
\toprule
Factor $H_g$ & \multicolumn{3}{c}{Positive directed edges $(\text{origin},\,\text{label},\,\text{target},\,\text{weight})$} \\
\midrule
$H_x=\langle u,v,x\rangle$ & $(0,x,0,1)$ & $(0,y,2,0)$ & $(2,y,1,2)$ \\
 & $(1,y,0,0)$ & $(2,x,3,0)$ & $(3,y,3,1)$ \\
\addlinespace[3pt]
$H_y=\langle u,v,y\rangle$ & $(0,x,1,0)$ & $(1,x,0,3)$ & $(0,y,0,1)$ \\
 & $(1,y,2,0)$ & $(2,x,2,1)$ & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:ak2}
On $\mathrm{AK}(2)=(x^2 y^{-3},\,xyxy^{-1}x^{-1}y^{-1})$, neither $H_x=\langle u,v,x\rangle$ nor $H_y=\langle u,v,y\rangle$ works. There is a free basis $(x,y,u_8,v_8)$ of $E$ with $u_8,v_8\in\ker b$ such that the cyclic proper free factor $\langle v_8\rangle$ works, reading $a(v_8)=y x^{-1} y x^{-1} y\in\Prim(X)$.
\end{proposition}
\begin{proof}
For $g\in\{x,y\}$, $b|_{H_g}$ sends $(u,v,g)$ to $(1,1,g)$, giving height $h(u,v,g)=(0,0,1)$. Direct tracing in Table~\ref{tab:ak2-graphs} gives loops $P_1,P_2,g$ at $0$ of weights $0,0,1$. To verify generation in the other direction, in $\Gamma_x$ take the tree $0\xrightarrow{y}2\xrightarrow{y}1$ together with $2\xrightarrow{x}3$. Its fundamental chords read
\[
 x,\qquad y^3=P_1^{-1}x^2,\qquad yxyx^{-1}y^{-1}=P_2^{-1}x .
\]
In $\Gamma_y$ use $0\xrightarrow{x}1\xrightarrow{y}2$. The chords read
\[
 y,\qquad x^2=P_1y^3,\qquad xyxy^{-1}x^{-1}=P_2y .
\]
Thus the two folded cores represent exactly $U_g=\langle P_1,P_2,g\rangle$ of rank three. The epimorphism $H_g\to U_g$ has rank drop zero, hence is injective. We have $m=0$, and the traced weights determine the required character on the generating set.

Restrict throughout to cyclically reduced primitive candidates, which use at most one sign of each generator by Subsection~\ref{subsec:christoffel-mod}. The signs of the two generators may differ. A bridge cannot occur since a return would require its inverse. Across the bridge $2\xrightarrow{x}3$ in $\Gamma_x$ the isolated $y$-loop has weight $1$ in the indicated direction, and across $1\xrightarrow{y}2$ in $\Gamma_y$ the isolated $x$-loop also has weight $1$. Neither can work. On the other side in $\Gamma_x$ rotate the walk to $0$ and read blocks $x$ and $y^3$ or their chosen inverses. For signed block counts $p,q_3$ the conditions are $p+2q_3=0$ and $\gcd(p,3q_3)=1$. Hence $(p,q_3)=\pm(2,-1)$. In $\Gamma_y$ the blocks are $x^2,y$ and the equations $3p_2+q=0$, $\gcd(2p_2,q)=1$ force $(p_2,q)=\pm(1,-3)$. In each case a block type occurs exactly once, so up to inversion and cyclic rotation only $x^2y^{-3}$ remains. The primitive class for $(2,-3)$ is represented by $xy^{-1}xy^{-2}$, which separates the two $x$'s. This rules out both factors. The sign restriction is essential, since $P_2$ itself closes with weight zero and coprime exponents on each graph.

On the other hand, starting from $(r_1,r_2)=(u,v)$ in $E$ and applying the following eight basis operations (left multiplication by an inverse is a derived move)
\begin{align*}
  r_2&\leftarrow r_1^{-1}r_2,& r_2&\leftarrow y^{-1}r_2 y,& r_1&\leftarrow x^{-1}r_1 x,& r_2&\leftarrow x^{-1}r_2 x,\\
  r_1&\leftarrow r_1 r_2,& r_2&\leftarrow y^{-1}r_2 y,& r_2&\leftarrow x r_2 x^{-1},& r_2&\leftarrow r_1^{-1}r_2
\end{align*}
produces
\[
  u_8 = x^{-1} u y^{-1} u^{-1} v y x,\qquad
  v_8 = x^{-1} y^{-1} v^{-1} u y u^{-1} x^2 y^{-1} x^{-1} y^{-1} u^{-1} v y x y x^{-1}
\]
in $\ker b$, with $(x,y,u_8,v_8)$ a free basis of $E$. Evaluating $a$ at $\mathrm{AK}(2)$ gives $a(v_8)=y x^{-1} y x^{-1} y$, which maps under $x\mapsto yx$ to $y x^{-2}$ and then under $y\mapsto y x^2$ to $y\in\Prim(X)$. Thus $\langle v_8\rangle$ (as well as $\langle u_8,v_8,x\rangle$ and $\langle u_8,v_8,y\rangle$) works for $\mathrm{AK}(2)$.
\end{proof}

\subsection{Uniform linear lower bound across all proper free factors}\label{subsec:guard-family}

To prove Theorem~\ref{thm:linear-lower-bound}, fix an integer $N\ge 1$, put $m=2N\ge 2$, and define in $X=F(x,y)$:
\begin{equation}\label{eq:guards-and-cores}
\begin{aligned}
  S_1 &= x^m y^m x^{2m} y x, & W_1 &= x y^2 x^{-1} y^{-1}, \\
  S_2 &= y^m x^m y^{2m} x^2, & W_2 &= x W_1 = x^2 y^2 x^{-1} y^{-1},
\end{aligned}
\end{equation}
together with $T_1=S_1 W_1 S_1^{-1}$, $T_2=S_2 W_2 S_2^{-1}$, and
\begin{equation}\label{eq:pn-family}
  P(N) = \bigl(P_1(N),\,P_2(N)\bigr) = \bigl(T_1 T_2,\; T_1 T_2^2\bigr).
\end{equation}
Call $\{x,y\}$ the \emph{data letters} and $\{u,v\}$ the \emph{tip letters} of $E=F(x,y,u,v)$. A \emph{tip automorphism} of $E$ is an automorphism $\psi\in\Aut(E)$ satisfying $\psi(x)=x$, $\psi(y)=y$, and $\psi(F(u,v))=F(u,v)$.

\begin{lemma}\label{lem:protect}
Let $w\in E$ be a cyclically reduced word that involves at least one tip letter ($u^{\pm 1}$ or $v^{\pm 1}$) and contains none of the four length-$2m$ words
\[
  x^m y^m,\qquad y^m x^m,\qquad y^{-m} x^{-m},\qquad x^{-m} y^{-m}
\]
as a subword of any cyclic data segment of $w$. Let $\psi\in\Aut(E)$ be any tip automorphism and let $\tau\colon E\to X$ be the evaluation homomorphism fixing $x,y$ and sending $(u,v)\mapsto (T_1,T_2)$. Then $\tau(\psi(w))\notin\Prim(X)$.
\end{lemma}
\begin{proof}
Suppose first that $w\in F(u,v)$ contains no data letters. Because $w$ is cyclically reduced and nonempty, $w\ne 1$, so $\psi(w)\ne 1$ in $F(u,v)$. Let $z\in F(u,v)\setminus\{1\}$ be the cyclic reduction of $\psi(w)$; then $\tau(z)$ is conjugate in $X$ to $\tau(\psi(w))$. Group $z$ cyclically into maximal nonzero powers of $u$ and $v$. If $z$ consists of a single cyclic block $u^e$ or $v^e$ ($e\in\Z\setminus\{0\}$), then $\tau(z)=S_i W_i^e S_i^{-1}$ ($i\in\{1,2\}$) is conjugate to $W_i^e$. For $e>0$, adjacent copies of $W_i$ meet at $y^{-1}\cdot x$ without cancellation, and $W_i^e$ begins with $x$ and ends with $y^{-1}$; for $e<0$, $W_1^{-1}=yxy^{-2}x^{-1}$ and $W_2^{-1}=yxy^{-2}x^{-2}$ begin with $y$ and end with $x^{-1}$, so $W_i^e=(W_i^{-1})^{|e|}$ again has no cancellation. In both signs, $W_i^e$ is cyclically reduced and contains both $x$ and $x^{-1}$, whence $W_i^e\notin\Prim(X)$.

In all remaining cases (either $z\in F(u,v)$ has $R\ge 2$ alternating tip-power blocks separated by empty data segments $g_s=1$, or $w$ alternates nonempty freely reduced tip segments $U_s\in F(u,v)\setminus\{1\}$ with nonempty freely reduced data segments $g_s\in F(x,y)\setminus\{1\}$ avoiding the four forbidden subwords, in which case each $U'_s=\red(\psi(U_s))\in F(u,v)\setminus\{1\}$ remains nonempty and decomposes into alternating tip powers without touching the intervening $g_s$), $\tau(\psi(w))$ is conjugate in $X$ to a cyclic product
\[
  \prod_{s=1}^R \bigl(S_{i_s} W_{i_s}^{e_s} S_{i_s}^{-1}\bigr)\, g_s =_{\mathrm{cyc}} \prod_{s=1}^R W_{i_s}^{e_s}\,\bigl(S_{i_s}^{-1} g_s S_{i_{s+1}}\bigr)\qquad (R\ge 1,\; i_{R+1}=i_1),
\]
where for each $1\le s\le R$, $e_s\in\Z\setminus\{0\}$, $g_s\in F(x,y)$ is freely reduced and avoids the four forbidden length-$2m$ subwords, and $g_s=1$ occurs only when $i_s\ne i_{s+1}$.

Consider any join $J=\red(S_i^{-1} g S_j)$ with $(i,g,j)=(i_s,g_s,i_{s+1})$. Observe from~\eqref{eq:guards-and-cores} that $|S_1|=|S_2|=4m+2$, both $S_1$ and $S_2$ end in $x$ (so both $S_1^{-1}$ and $S_2^{-1}$ begin with $x^{-1}$), the length-$2m$ prefixes of $S_1,S_2$ are $x^m y^m$ and $y^m x^m$, and the length-$2m$ suffixes of $S_1^{-1},S_2^{-1}$ are $y^{-m}x^{-m}$ and $x^{-m}y^{-m}$. When reducing $S_i^{-1} g$, at most $k<2m$ letters can cancel, for cancelling $2m$ letters would force $g$ to start with $\mathrm{pref}_{2m}(S_i)\in\{x^m y^m,y^m x^m\}$. Symmetrically, reducing $g S_j$ cancels at most $l<2m$ letters, else $g$ would end with $(\mathrm{pref}_{2m}(S_j))^{-1}\in\{y^{-m}x^{-m},x^{-m}y^{-m}\}$.
\begin{itemize}
\item If $g$ is not completely absorbed by the two sides, a nonempty middle subword of $g$ separates the surviving prefix of $S_i^{-1}$ (length $4m+2-k>2m+2$) from the surviving suffix of $S_j$ (length $4m+2-l>2m+2$), so $J$ starts with the first letter $x^{-1}$ of $S_i^{-1}$ and ends with the last letter $x$ of $S_j$.
\item If $g$ is completely cancelled, then $g=\mathrm{pref}_k(S_i)\,(\mathrm{pref}_{l_0}(S_j))^{-1}$ with $k+l_0=|g|$ and $0\le k,l_0<2m$, reducing $J$ to $L^{-1} R$, where $L=S_i\lbrack k\dots 4m+1\rbrack$ and $R=S_j\lbrack l_0\dots 4m+1\rbrack$ in zero-based indexing. When $i\ne j$, at relative offset $t=2m<2m+2\le 4m+1-\max(k,l_0)$, the indices $k+2m$ and $l_0+2m$ both lie in $\lbrack 2m,4m-1\rbrack$ (the third run of $S_1$ and $S_2$, consisting of $x^{2m}$ and $y^{2m}$ respectively), so $L\lbrack 2m\rbrack\ne R\lbrack 2m\rbrack$. When $i=j$, equality $k=l_0$ would imply $g=1$, which is excluded when $i=j$; assuming by symmetry that $0\le l_0<k\le 2m-1$, at relative offset $t=4m-k<4m+1-k$, we have $L\lbrack t\rbrack=S_i\lbrack 4m\rbrack$ (which is $y$ for $i=1$ and $x$ for $i=2$) whereas $2m+1\le l_0+4m-k\le 4m-1$ lies strictly inside the third run of $S_i$, giving $R\lbrack t\rbrack=x\ne y$ for $i=1$ and $R\lbrack t\rbrack=y\ne x$ for $i=2$. Thus in every case a letter mismatch occurs strictly before the final index $4m+1$ of either suffix, so $J=L^{-1}R$ again begins with $x^{-1}$ and ends with $x$ (in particular, $|J|\ge 2$).
\end{itemize}

Finally, for $i\in\{1,2\}$, $W_i^e$ starts with $x$ and ends with $y^{-1}$ when $e>0$, and starts with $y$ and ends with $x^{-1}$ when $e<0$. Against a preceding join $J$ ending in $x$ ($x\cdot x$ or $x\cdot y$) and a following join $J$ starting in $x^{-1}$ ($y^{-1}\cdot x^{-1}$ or $x^{-1}\cdot x^{-1}$), zero boundary cancellation occurs anywhere around the cycle. Hence $\prod_{s=1}^R W_{i_s}^{e_s} J_s$ is already cyclically reduced and contains both $x$ and $x^{-1}$, ruling out primitivity in $X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:linear-lower-bound}]
In~\eqref{eq:guards-and-cores}--\eqref{eq:pn-family}, $|S_1|=|S_2|=4m+2$, $|W_1|=5$, and $|W_2|=6$. Neither $S_1 W_1 S_1^{-1}$ ($x\cdot x$ and $y^{-1}\cdot x^{-1}$) nor $S_2 W_2 S_2^{-1}$ nor the join $S_1^{-1} S_2$ ($x^{-1}\cdot y$) nor $W_2^2$ ($y^{-1}\cdot x^2$) suffers cancellation, while $T_2^2=S_2 W_2^2 S_2^{-1}$ cancels exactly the internal $S_2^{-1} S_2$. Both $P_1(N)$ and $P_2(N)$ start with $x$ and end with $y^{-1}$, so both are cyclically reduced, with lengths $|P_1(N)|=(8m+9)+(8m+10)=16m+19$ and $|P_2(N)|=(8m+9)+2(4m+2)+12=16m+25$, totaling $|P(N)|=32m+44=64N+44$.

To verify~(2) (and $P(N)\in\mathcal{A}$), apply $19$ elementary moves of Definition~\ref{def:moves-readings}:
\begin{itemize}
\item invert row~$2$, right-multiply row~$2$ by row~$1$, invert row~$2$ ($3$ moves, reaching $(T_1 T_2,T_2)$);
\item invert row~$2$, right-multiply row~$1$ by row~$2$, invert row~$2$ ($3$ moves, reaching $(T_1,T_2)$);
\item conjugate row~$1$ by $S_1^{-1}$ and row~$2$ by $S_2^{-1}$ ($2$ moves, reaching $(W_1,W_2)$);
\item invert row~$2$, right-multiply row~$1$ by row~$2$, invert row~$2$, and invert row~$1$ ($4$ moves, since $(W_1 W_2^{-1})^{-1}=x$, reaching $(x,x^2 y^2 x^{-1} y^{-1})$);
\item conjugate row~$2$ by $x^{-2}$ ($1$ move, reaching $(x,y^2 x^{-1} y^{-1} x^2)$);
\item invert row~$1$, right-multiply row~$2$ by row~$1$ twice, invert row~$1$ ($4$ moves, reaching $(x,y^2 x^{-1} y^{-1})$);
\item conjugate row~$2$ by $y^{-1}$ ($1$ move, reaching $(x,y x^{-1})$) and right-multiply row~$2$ by row~$1$ ($1$ move, reaching $(x,y)$).
\end{itemize}

For the upper bound in~\eqref{eq:mu-window}, let $\theta\in\Aut(E)$ fix $x,y$ and send $(u,v)\mapsto (uv,uv^2)$, with inverse $\theta^{-1}(u)=uv^{-1}u$, $\theta^{-1}(v)=u^{-1}v$. Then
\[
  p = S_2^{-1}\theta^{-1}(v) S_2\, S_1^{-1}\theta^{-1}(u)^{-1} S_1 = S_2^{-1} u^{-1} v S_2\, S_1^{-1} u^{-1} v u^{-1} S_1
\]
is obtained from $(x,y,u,v)$ by $\theta^{-1}$, data conjugations, and one Nielsen product, so $p\in\Prim(E)\cap\ker b$ and $H=\langle p\rangle$ is a rank-one proper free factor of $E$ with $a(p)=(S_2^{-1}T_2 S_2)(S_1^{-1}T_1^{-1}S_1)=W_2 W_1^{-1}=x\in\Prim(X)$. Because $S_2 S_1^{-1}$ cancels a single $x\cdot x^{-1}$ pair, $|p|=(4m+2)+2+(8m+2)+3+(4m+2)=16m+11=32N+11$; moreover, $p$ begins with $x^{-2}$ and ends with $yx$, so folding the single outer $x^{-1}\cdots x$ pair yields a lollipop Stallings graph of $1+(32N+9)=32N+10$ vertices, giving $\mu(P(N))\le 32N+10$.

For the lower bound $\mu(P')>N$ in~\eqref{eq:mu-window} and~(1), any pair $P'$ obtained from $P(N)=\tau(\theta(u),\theta(v))$ by row Nielsen moves has evaluation map $a'=\tau\circ\psi$ for some tip automorphism $\psi\in\Aut(E)$. Let $H<E$ be any nontrivial proper free factor ($1\le\rk(H)\le 3$) whose based Stallings graph $(\Gamma_H,v_0)$ satisfies $|V(\Gamma_H)|\le N$, and let $\Gamma_{\mathrm{data}}$ be the subgraph of $\{x,y\}$-edges of $\Gamma_H$.
\begin{itemize}
\item \emph{Case 1: Every connected component of $\Gamma_{\mathrm{data}}$ has rank at most $1$.} In a folded graph component $C$ of at most $N$ vertices, any directed monochromatic run $z^m$ ($z\in\{x^{\pm 1},y^{\pm 1}\}$, $m=2N>N$) visits $m+1>|V(C)|$ vertices and hence starts and ends on a simple directed $z$-cycle by partial injectivity. If $C$ contained a walk labeled $z_1^m z_2^m$ with $z_1\in\{x^{\pm 1}\}$ and $z_2\in\{y^{\pm 1}\}$, $C$ would contain two edge-disjoint cycles of labels $z_1$ and $z_2$, forcing $\rk(C)\ge 2$, a contradiction. The reverse order is excluded by reversing the walk and inverting the labels. Thus no reduced walk in $\Gamma_{\mathrm{data}}$ contains any of the four forbidden words of Lemma~\ref{lem:protect}. For any $w_0\in H\cap\ker b\setminus\{1\}$, its cyclic reduction $w$ in $E$ involves at least one tip letter (since $b|_{F(x,y)}=\mathrm{id}_{F(x,y)}$) and labels a closed walk in the folded graph $\Gamma_H$, so every cyclic data segment of $w$ is a walk in $\Gamma_{\mathrm{data}}$ and avoids the forbidden subwords. Lemma~\ref{lem:protect} gives $a'(w_0)\sim\tau(\psi(w))\notin\Prim(X)$, so $D_H(P')\cap\Prim(X)=\varnothing$.
\item \emph{Case 2: Some connected component $C$ of $\Gamma_{\mathrm{data}}$ has rank at least $2$.} Pick $v_1\in V(C)$ and rebase $\Gamma_H$ at $v_1$; this replaces $H$ by a conjugate $H'=g^{-1}Hg$, which remains a proper free factor of $E$ of rank $\rk(H')\le 3$ with $D_{H'}(P')$ conjugate in $X$ to $D_H(P')$. In $(\Gamma_H,v_1)$, we have $\pi_1(C,v_1)=H'\cap F(x,y)$, which is a free factor of $F(x,y)$ by Lemma~\ref{lem:ambient-primitive}(2). Since $\rk(C)\ge 2=\rk(F(x,y))$, $\pi_1(C,v_1)=F(x,y)$; by foldedness of $C$, both length-one words $x$ and $y$ must close as loops at $v_1$. Choose a spanning tree $T$ of $\Gamma_H$. Apart from the two data loops $x,y$ at $v_1$, $\Gamma_H\setminus T$ has at most one further chord $e_*$ because $\rk(H')\le 3$. If there is no third chord, $H'=F(x,y)$ has $H'\cap\ker b=\{1\}$. Otherwise, let $t_0$ be the $T$-fundamental basis word of $e_*$ at $v_1$. Because $|V(\Gamma_H)|\le N$, each simple $T$-path from $v_1$ has length at most $N-1$, so $|t_0|\le (N-1)+1+(N-1)=2N-1$. Since $t_0$ involves at least one tip letter (otherwise $t_0\in F(x,y)$, contradicting independence of the three basis elements), $|b(t_0)|\le |t_0|-1\le 2N-2$. Putting $p_0=t_0\,b(t_0)^{-1}\in H'$ (interpreting $b(t_0)\in F(x,y)\le H'$), $(p_0,x,y)$ is a $b|_{H'}$-adapted free basis of $H'$ with single killed letter $p_0\ne 1$ of length $|p_0|\le 4N-3<4N=2m$. Its cyclic reduction $w$ in $E$ involves a tip letter and has $|w|\le 4N-3<2m$, so no cyclic data segment of $w$ has length $2m$. Lemma~\ref{lem:protect} yields $a'(p_0)\notin\Prim(X)$, and Case $d=1$ of Subsection~\ref{subsec:factor-reduction} concludes $D_{H'}(P')\cap\Prim(X)=\varnothing$.
\end{itemize}
Hence no proper free factor with $\nu(H)\le N$ works for $P'$, proving $\mu(P')>N$.
\end{proof}

\begin{remark}\label{rem:conjugation-sensitivity}
The uniform lower bound of Theorem~\ref{thm:linear-lower-bound}(1) concerns the row-Nielsen orbit alone. From the Nielsen-equivalent pair $(T_1,T_2)$, two separate row conjugations give $(W_1,W_2)$. Now $\langle u,v\rangle$ works since $vu^{-1}$ reads $W_2W_1^{-1}=x$. Thus $\mu(W_1,W_2)=1$. No constancy of $\mu$ on a Nielsen orbit is asserted.
\end{remark}

\section{The existential quantifier, normal generation, and the rank boundary}\label{sec:higher}

\begin{proof}[Proof of Proposition~\ref{prop:computable-bound}]
Suppose first that $\mu(P)\le f(|P|)$ on $\mathcal{A}$ for a total computable function $f\colon\N\to\N$. Given $P\in X^2$, check $|\Delta(P)|=1$; if false, reject. Otherwise compute $M=f(|P|)$, enumerate the finitely many connected based folded graphs $(\Gamma,v_0)$ over $\{x,y,u,v\}$ with $1\le |V(\Gamma)|\le M$ and $1\le |E_+(\Gamma)|-|V(\Gamma)|+1\le 3$, extract a spanning-tree basis $F$ for each, and invoke Theorem~\ref{thm:specified-factor} to test whether $F$ defines a proper free factor of $E$ that works for $P$. By Theorem~\ref{thm:criterion} and the bound $\mu(P)\le M$ on $\mathcal{A}$, $P\in\mathcal{A}$ if and only if at least one enumerated graph succeeds.

Conversely, assume membership in $\mathcal{A}$ is decidable on $X^2$. Given $L\in\N$, list all finitely many pairs $P=(P_1,P_2)$ of freely reduced words in $X$ with $|P_1|+|P_2|=L$ and use the decider to form $\mathcal{A}_L=\{P\in\mathcal{A} : |P|=L\}$. For each $P\in\mathcal{A}_L$, Theorem~\ref{thm:criterion} guarantees $\mu(P)<\infty$; compute $\mu(P)$ exactly by enumerating $M=1,2,\dots$ and running Theorem~\ref{thm:specified-factor} on all based folded graphs of size $M$ and rank in $\{1,2,3\}$ until the first working proper free factor is found. Setting $f(L)=\max(\{0\}\cup\{\mu(P) : P\in\mathcal{A}_L\})$ defines a total computable function bounding $\mu(P)$ by $f(|P|)$ on $\mathcal{A}$.
\end{proof}

\begin{remark}\label{rem:promise-and-sections}
Testing $|\Delta(P)|=1$ first and then enumerating proper factors by size semidecides $\mathcal A$. A finite cutoff without a sufficient bound gives no general rejection rule. Proposition~\ref{prop:computable-bound} concerns all inputs, with no promise of normal generation.

Suppose an ordinary reduction to the standard basis is given after adjoining extra generator--relator pairs $(z_i,z_i)$. Lift the reduction to formal tips $u,v,t_i$ with conjugators in the enlarged data group. Each resulting row belongs to the normal closure of those tips and evaluates to its matching data generator. Substitute the same arbitrary $k_i\in\ker b$ for $z_i$ and $t_i$. The resulting rows lie in $\ker b$, and applying $a$ agrees with the enlarged evaluation followed by $z_i\mapsto a(k_i)$. Hence the first two rows read $x,y$ and give a section. As after Corollary~\ref{cor:section-intersection}, mere existence of a section already follows from normal generation. This argument gives no required intersection of its image with a proper factor.
\end{remark}

To establish Theorem~\ref{thm:rank-threshold}, we first observe what happens when properness of the factor $H<E$ is dropped in Theorem~\ref{thm:criterion}.

\begin{lemma}\label{lem:full-source-normal}
For every pair $P=(P_1,P_2)\in X^2$, one has $D_E(P)=\nc{P_1,P_2}_X$, and
\[
  P\in\mathcal{B} \quad\Longleftrightarrow\quad |\Delta(P)|=1\text{ and }D_E(P)\cap\Prim(X)\ne\varnothing.
\]
\end{lemma}
\begin{proof}
Since $(u,v,x,y)$ is a $b$-adapted free basis of $E$ with killed list $(u,v)$, $\ker b=\nc{u,v}_E$; because $a\colon E\twoheadrightarrow X$ is surjective and sends $(u,v)\mapsto (P_1,P_2)$, $D_E(P)=a(\ker b)=\nc{P_1,P_2}_X$. If $P\in\mathcal{B}$, then $D_E(P)=X$, so $|\Delta(P)|=1$ and $x\in D_E(P)\cap\Prim(X)$. Conversely, if $|\Delta(P)|=1$ and $w\in\nc{P_1,P_2}_X\cap\Prim(X)$, extend $w$ to a free basis $(w,c)$ of $X$. Then $G=X/\nc{P_1,P_2}_X$ is generated by the single image of $c$ (hence abelian) and has trivial abelianization $G^{\mathrm{ab}}\cong\Z^2/M(P)^{\mathsf T}\Z^2=\{0\}$ because $|\Delta(P)|=1$ (hence perfect). Thus $G=\{1\}$ and $P\in\mathcal{B}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank-threshold} and Corollary~\ref{cor:conditional-undecidability}]
Let $P=(P_1,P_2)\in X^2$ be any unimodular input pair ($|\Delta(P)|=1$). Omit empty index ranges, in particular the extra letters $w_i$ for $s=4$ and lists beginning at $i=2$ for $n=3$ below.

For~(1), fix $s\ge 4$ and let $F_s=F(x,y,u,v,w_5,\dots,w_s)$. Define the fixed epimorphism $\beta\colon F_s\twoheadrightarrow X$ by $\beta(x,y)=(x,y)$ and $\beta(u)=\beta(v)=\beta(w_5)=\dots=\beta(w_s)=1$, and define $\alpha_P\colon F_s\twoheadrightarrow X$ by $\alpha_P(x,y,u,v)=(x,y,P_1,P_2)$ and $\alpha_P(w_5)=\dots=\alpha_P(w_s)=1$. Then $\alpha_P(\ker\beta)=\nc{P_1,P_2}_X=D_E(P)$, so by Lemma~\ref{lem:full-source-normal} (since $|\Delta(P)|=1$), $\alpha_P(\ker\beta)\cap\Prim(X)\ne\varnothing$ if and only if $P\in\mathcal{B}$.

For~(2), fix $n\ge 3$ and put $m=n-2\ge 1$. Let $X_n=F(x,y,z_1,\dots,z_m)\cong F_n$ and $E_n=F(x,y,z_1,\dots,z_m,u,v,t_1,\dots,t_m)\cong F_{2n}$. Let $b_n\colon E_n\twoheadrightarrow X_n$ fix $x,y,z_1,\dots,z_m$ and kill $u,v,t_1,\dots,t_m$. Define the fixed $(2n-1)$-element tuple $\mathcal{F}_n$ in $E_n$ (independent of $P$) by
\[
  \mathcal{F}_n = \bigl(x,\,y,\,u,\,v,\; z_2,\dots,z_m,\; t_1 z_1^2,\; t_2 z_1 z_2 z_1^{-1},\dots, t_m z_1 z_m z_1^{-1}\bigr),
\]
and put $H_n=\langle\mathcal{F}_n\rangle\le E_n$. Adjoining $z_1$ to $\mathcal{F}_n$ allows triangular recovery of $t_1=(t_1 z_1^2)z_1^{-2}$ and $t_i=(t_i z_1 z_i z_1^{-1})(z_1 z_i^{-1}z_1^{-1})$ ($2\le i\le m$), so $(\mathcal{F}_n,z_1)$ is Nielsen-equivalent to the standard basis of $E_n$; hence $\mathcal{F}_n$ is a free basis of a fixed corank-one free factor $H_n<E_n$ ($E_n=H_n*\langle z_1\rangle$).

Examine $b_n(\mathcal{F}_n)$. In $F(z_1,\dots,z_m)$, the two-vertex Schreier coset graph for the index-two subgroup $K_{\mathrm{even}}=\{w\in F(z_1,\dots,z_m) : \exp_{z_1}(w)\in 2\Z\}$ (with $z_1$ exchanging the two vertices and $z_2,\dots,z_m$ looping at both) yields the Schreier free basis $(z_2,\dots,z_m,\,z_1^2,\,z_1 z_2 z_1^{-1},\dots,z_1 z_m z_1^{-1})$ of $K_{\mathrm{even}}$. Consequently, $b_n$ kills $u,v$ and maps the remaining $2n-3$ entries of $\mathcal{F}_n$ bijectively onto a free basis of $F(x,y)*K_{\mathrm{even}}\le X_n$. Thus, after moving $u,v$ to the front, $\mathcal{F}_n$ is a $b_n|_{H_n}$-adapted free basis of $H_n$ with killed list $(u,v)$, giving $H_n\cap\ker b_n=\nc{u,v}_{H_n}$.

Now assign to $P=(P_1,P_2)$ ($|\Delta(P)|=1$) the balanced unimodular $n$-tuple $\widehat{P}=(P_1,P_2,z_1,\dots,z_m)\in X_n^n$ ($|\Delta(\widehat{P})|=|\Delta(P)|=1$), with evaluation map $a_{n,\widehat{P}}\colon E_n\twoheadrightarrow X_n$ fixing $x,y,z_1,\dots,z_m$ and sending $(u,v,t_1,\dots,t_m)\mapsto\widehat{P}$. Because $F(x,y)\subseteq a_{n,\widehat{P}}(H_n)\subseteq X_n$ and $a_{n,\widehat{P}}(u,v)=(P_1,P_2)$, we obtain the sandwich
\[
  \nc{P_1,P_2}_X \subseteq D_{H_n}(\widehat{P}) = a_{n,\widehat{P}}\bigl(\nc{u,v}_{H_n}\bigr) \subseteq \nc{P_1,P_2}_{X_n}.
\]
If $P\in\mathcal{B}$, then $\nc{P_1,P_2}_X=X$, so $x\in D_{H_n}(\widehat{P})\cap\Prim(X_n)\ne\varnothing$. Conversely, suppose $P\notin\mathcal{B}$ (while $|\Delta(P)|=1$). Then $G=X/\nc{P_1,P_2}_X$ is a nontrivial two-generator perfect group; since no nontrivial perfect group is cyclic, the minimum number of generators of $G$ is $2$. Because $X_n=X*F(z_1,\dots,z_m)$, we have $X_n/\nc{P_1,P_2}_{X_n}\cong G*F_m$. By Grushko's rank theorem~\cite{Grushko1940} (see also~\cite[Theorem~6.2]{KapovichWeidmannMyasnikov2005}), the minimum number of generators of $G*F_m$ is $2+m=n$. If $D_{H_n}(\widehat{P})$ contained any element $w\in\Prim(X_n)$, then $w\in\nc{P_1,P_2}_{X_n}$ would belong to a free basis $(w,e_2,\dots,e_n)$ of $X_n$, and the images of $e_2,\dots,e_n$ would generate $X_n/\nc{P_1,P_2}_{X_n}\cong G*F_m$ with $n-1$ elements, a contradiction. Hence $D_{H_n}(\widehat{P})\cap\Prim(X_n)\ne\varnothing$ if and only if $P\in\mathcal{B}$, proving Theorem~\ref{thm:rank-threshold}. Both transformations copy the two input words and use only fixed additional words for the chosen rank. They are linear time on explicit words for each fixed rank.

For Corollary~\ref{cor:conditional-undecidability}, every pair $P\in X^2$ with $|\Delta(P)|\ne 1$ has nontrivial abelianization $X^{\mathrm{ab}}/M(P)^{\mathsf T}X^{\mathrm{ab}}\ne\{0\}$ and is effectively excluded from $\mathcal{B}$, so deciding $\mathcal{B}$ on $X^2$ reduces effectively to deciding $\mathcal{B}$ on unimodular pairs. Under~\cite[Theorem~B]{MacManusVankov2026}, $\mathcal{B}$ is undecidable, so~(1) follows from Theorem~\ref{thm:rank-threshold}, and if a computable bound $f$ as in Proposition~\ref{prop:computable-bound} existed, $\mathcal{A}$ would be decidable and therefore could not coincide with the undecidable set $\mathcal{B}$, giving~(2).
\end{proof}

\begin{remark}\label{rem:rank-one-and-abelian}
In balanced rank $n=1$ the orbit of $(x)$ is $\{(x),(x^{-1})\}$. In rank two a primitive donor $x$ leaves a cyclic quotient, where conjugation acts trivially. With donor $x^2$ the quotient is $C_2*\Z$, in which $xyx^{-1}$ and $y$ differ by free product normal form. Thus the cyclic quotient argument in the proof of Theorem~\ref{thm:criterion} depends on the donor.
\end{remark}

\section{Verification and reproducibility}\label{sec:checks}

The following finite consistency checks used Python~3.12.3 with assertions enabled and the project solver. They are separate from the proofs and the input assumed in Corollary~\ref{cor:conditional-undecidability}. The prototype uses a finite letter alphabet. Larger finite free targets for $\beta$ can be encoded injectively by $z_i\mapsto s^i t s^{-i}$ in $F(s,t)$, since consecutive distinct generator blocks leave nonzero separating powers of $s$.
\begin{enumerate}
\item \emph{Incomplete weighted graphs and Sturmian run contractions:} Exact agreement between the multiaffine family enumerator of Subsection~\ref{subsec:incomplete-graphs} and direct mechanical Christoffel-word walks across all $662$ connected incomplete folded graphs of ranks $1,2,3$ on $1$ to $3$ labeled vertices ($2$ at $1$ vertex, $26$ at $2$ vertices, and $634$ at $3$ vertices) for all $47$ coprime nonnegative slopes $(p,q)$ with $1\le p+q\le 12$ ($31{,}114$ graph--slope comparisons with distinct base-$17$ edge weights encoding individual directed edge multiplicities), and a check of Example~\ref{ex:mixed-bilinear}. On twelve four-vertex graphs including $\Gamma_x$ the drafting checks compared $156$ targets in the direction from bounded witnesses to solver acceptance. Review tests compared both sets of attainable weights through length $14$ using powers of $19$ on the same graph sample ($3{,}120$ graph, sign and slope choices).
\item \emph{Bilinear Diophantine and complete double-cover solvers:} Exact agreement of the bilinear solver for~\eqref{eq:bilinear} with exhaustive search over $\lbrack 0,55\rbrack^2$ across all $11^4=14{,}641$ coefficient tuples $(D,B_1,C_1,A_2)\in\lbrack -5,5\rbrack^4$ (where $|K|\le 50$ bounds divisor solutions inside $\lbrack 0,55\rbrack^2$); and bounded witness tests for the double-cover solver across all three connected two-sheeted covers of $R_{\{x,y\}}$ on $11{,}319$ signed weight--target instances in $\lbrack -3,3\rbrack^3\times\lbrack -5,5\rbrack$ plus $5{,}491$ asymmetric four-edge weight tests. A further $4{,}170$ signed two-sheet examples checked the basis change and formula~\eqref{eq:double-weight} against direct walks. A finite witness search alone cannot certify negative answers.
\item \emph{Factor validation, Nielsen invariance, and archival controls:} Exact agreement of single-word free-factor validation (\texttt{factor\_basis}) with rank-two primitivity across all $1{,}457$ freely reduced words of length at most $6$; invariance of $\alpha(\ker\beta)\cap\Prim(X)\ne\varnothing$ under $240$ random domain-basis Nielsen transformations; replay of Proposition~\ref{prop:ak2} on $\mathrm{AK}(2)$; and evaluation of the two coordinate factors $H_x,H_y$ across an archived corpus of $581$ rank-two pairs recorded as trivializable ($1{,}162$ tests, yielding $7$ rank-two hits and $1{,}155$ rank-three misses).
\item \emph{Guard family, elementary paths, and higher-rank thresholds:} Direct verification of the $8$-step swap~\eqref{eq:swap} by inversions and right multiplications; verification of the $19$-move elementary ordinary reduction $P(N)\to (x,y)$, reduced witness length $|p|=32N+11$, Stallings vertex count $\nu(\langle p\rangle)=32N+10$, all $135{,}096$ guard-offset tuples $(i,j,k,l_0)$ with $(i,k)\ne(j,l_0)$, and $1{,}375$ sampled reduced data gaps across $N\in\{1,2,3,5,11,19,40\}$; exhaustive enumeration of all nontrivial proper free factors of $E$ with $\nu(H)\le N$ at $N=1$ ($14$ graphs) and $N=2$ ($494$ graphs), or $15$ and $495$ including the automatically failing trivial core, confirming zero working proper free factors of size at most $N$ for $P(1)$ and $P(2)$; and verification of the Schreier basis and triangular completion of $\mathcal{F}_n$ in Theorem~\ref{thm:rank-threshold}(2) for $3\le n\le 10$, together with an order-$60$ image check for the unimodular $A_5$-quotient negative control $(x^2 y^{-3},\,x^2 (y x^{-1})^5)$ (mapped into $A_5$ via $x\mapsto (1\;2)(3\;4)$, $y\mapsto (1\;3\;5)$).
\end{enumerate}

\emph{Boundary of formal proof evidence.} No Lean proof is claimed for this paper. Related Lean~\texttt{4.34.1} sources compare multisets of evaluated adapted lists via tree ratings and separately connect a multiset relation to ordered moves for balanced tuples. Lemma~\ref{lem:adapt} here uses ordered tuples and graph folds. Separate Lean~\texttt{4.37.1} projects address initial pivots, a normalized cancellation hypothesis on all tips, and primitive-word languages. These do not establish the proper-factor criterion, integer-weighted algorithm, size bounds or higher-rank reductions. The build and test records are held separately from the manuscript source archive.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}